\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,mathrsfs,amsmath,amssymb,amsthm,mathtools,esint}
\usepackage[letterpaper,textwidth=15.65cm,textheight=23.9cm,
            centering,headsep=17pt]{geometry}
\usepackage{microtype,xcolor,array,booktabs,xurl}
\definecolor{ink}{HTML}{194B65}
\usepackage[unicode,colorlinks=true,allcolors=ink,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={The regular dodecagon maximizes the first Fourier zero of symmetric planar convex domains},pdfauthor={Yibo Peng, Haotian Tang, Zhihao Zheng},pdfsubject={Mathematics},pdfkeywords={Fourier zeros, convex geometry, dodecagon, support functions, validated numerics}}
\ifdefined\pdfgentounicode\pdfgentounicode=1\fi
\ifdefined\pdfinterwordspaceon\pdfinterwordspaceon\fi

\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}

\numberwithin{equation}{section}

\title[The first Fourier zero and the dodecagon]{The regular dodecagon maximizes the first Fourier zero of symmetric planar convex domains}
\author[Y. Peng]{Yibo Peng\textsuperscript{1}}
\author[H. Tang]{Haotian Tang\textsuperscript{1}}
\author[Z. Zheng]{Zhihao Zheng\textsuperscript{2}}
\makeatletter
\renewcommand{\@setauthors}{%
  \begingroup
    \centering\author@andify\authors
    \vskip 12pt
    {\normalsize\scshape\authors\par}
    \vskip 5pt
    {\footnotesize
      \textsuperscript{1}\,School of Mathematical Sciences, Beijing Normal University, Beijing, China\par
      \textsuperscript{2}\,School of Physics and Astronomy, Beijing Normal University, Beijing, China\par}
    \vskip 6pt
  \endgroup}
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  \z@{0.78\linespacing\@plus.25\linespacing\@minus.12\linespacing}%
  {0.28\linespacing}{\normalfont\normalsize\bfseries\raggedright}}
\makeatother

\date{}
\newcommand{\R}{\mathbb R}

\newcommand{\Z}{\mathbb Z}

\newcommand{\norm}[1]{\left\|#1\right\|}

\newcommand{\dd}{\,\mathrm d}

\newcommand{\E}{\mathbb E}
\newcommand{\T}{\mathbb T}
\begin{document}
\begin{abstract}
Among centrally symmetric planar convex domains of area \(\pi\), the regular dodecagon uniquely maximizes the distance to the first real Fourier zero. The deficit is at least \(10^{-8}\min(1,d^2)\) for the centered Hausdorff distance \(d\) to the rotation family, and exponent two is sharp. The proof combines a finite interval certificate for global localization with an exact negative definite quadratic form for arbitrarily small deviations.
\end{abstract}
\maketitle

\section{Problem, result and proof architecture}
For a centrally symmetric compact convex body \(\Omega\subset\R^2\) of positive area centered at zero, set
\[
 \kappa(\Omega)=\inf\{|\xi|:\int_\Omega e^{\mathrm i\xi\cdot z}\dd z=0\}.
\]
Passing to the closure or interior does not change the integral; the boundary of a convex body has measure zero. Centering multiplies the Fourier transform by a unit exponential and does not change its zeros. The transform is real by symmetry and continuous; its value at zero is the area \(\pi>0\), and it is positive at every point of norm strictly less than \(\kappa\). Denote by \(P=P_{12}\) the area-\(\pi\) regular dodecagon centered at zero and by \(k=\kappa(P)\) its first zero.

Georgiev, G\'{o}mez-Serrano, Levitin, Platt and Polterovich \cite{GGLLP} proved that the regular dodecagon maximizes \(\kappa\) among regular balanced polygons of area \(\pi\) (Theorem 1.5), with a certified nearest-zero direction and value (Theorem 1.7 and Section 4). Their Open Problem 1.6 asks whether it maximizes among \emph{all} convex balanced planar domains of that area. The paper also establishes a distinct higher-dimensional unboundedness result. We answer the planar question with quantitative uniqueness. The regular-polygon comparisons and their certified direction theorem are prior; we use the dodecagon as the reference shape, and record an independent direct benchmark calculation below.

\begin{theorem}\label{thm:main}
For every centrally symmetric planar convex body \(\Omega\) of area \(\pi\), translate its unique center of symmetry to zero and put
\[
 d_H^*(\Omega)=\min_{\theta\in[0,2\pi]}d_H(\Omega,\mathcal R_\theta P).
\]
Here \(d_H\) is Euclidean Hausdorff distance and \(\mathcal R_\theta\) is rotation by \(\theta\). Then
\[
 k-\kappa(\Omega)\ge10^{-8}\min\{1,(d_H^*(\Omega))^2\}.
\]
In particular equality of first-zero lengths holds precisely for the dodecagon up to rigid motion. The exponent two cannot be replaced by any smaller positive exponent with a fixed positive constant. No optimality claim is made for the displayed constant. For general area \(S>0\), let \(P_S=\sqrt{S/\pi}\,P\) and \(d_{H,S}^*(\Omega)\) be the centered distance to its rotation family. A dilation by \(t>0\) multiplies area by \(t^2\), Hausdorff distance by \(t\), and the first Fourier zero by \(1/t\), because the transformed integral is \(t^2\int_\Omega e^{\mathrm i t\xi\cdot z}\dd z\). Taking \(t=\sqrt{\pi/S}\) yields
\[
 \sqrt{\pi/S}\,k-\kappa(\Omega)
 \ge 10^{-8}\sqrt{\pi/S}\min\{1,(\pi/S)d_{H,S}^*(\Omega)^2\}.
\]
\end{theorem}

The proof is computer-assisted, with the following four kinds of inputs: a fixed-point integer annulus certificate, integer-interval estimates of analytic constants, an outward-rounded continuous-parameter covering, and an exact rational quadratic-form verification. The supplied \texttt{source.zip} contains \texttt{envelope.cpp}, \texttt{envelope.txt}, \texttt{analytic.py}, \texttt{cover.cpp}, \texttt{contact.py}, their recorded outputs, the supplementary \texttt{elementary\_audit.py}, and the \texttt{replay.py} wrapper and \texttt{certificate-input-SHA256SUMS}. The wrapper verifies the exact input/output hashes, compiles the original C++17 checkers with \texttt{-O3 -ffp-contract=off -fno-fast-math}, runs all original checks serially with assertions enabled, and compares their outputs byte for byte. The Python arithmetic checkers use the standard library and exact integer/fraction operations. There is no discretization of the space of bodies as a substitute for a continuous proof, and no positive minimum cutoff on the distance to the extremizer. We give the inequalities defining the certificates and their connection to the geometry; the executable code checks finite arithmetic and coverage, with all analytic tail bounds specified. No formal proof-checker verification is claimed.

\section{Annular restriction from positivity}
Fix \(k_0=3.83171\). Suppose \(\kappa(\Omega)>k_0\), and let \(\rho(\theta)\) be its radial function, \(r=\min\rho, R=\max\rho\). We establish
\begin{equation}\label{eq:annulus}
 0.975<\rho(\theta)<1.051\quad(\text{all }\theta).
\end{equation}
In a direction pointing to a farthest point, the supporting half-width is \(R\). The perpendicular section length \(l(t)\) is even, bounded, nonnegative and concave on \([-R,R]\) by planar convexity (see also \cite{Schneider}). On any compact subinterval of \((-R,R)\) it is Lipschitz, so its derivative exists almost everywhere and \(-l'\) is nonnegative and nondecreasing on \((0,R)\). For every \(0<\varepsilon<R/2\),
\[
 \int_0^{R-\varepsilon}(-l'(t))\dd t=l(0)-l(R-\varepsilon)\le l(0).
\]
By monotone convergence \(-l'\) is integrable on \((0,R)\), although \(l'(R^-)\) can equal \(-\infty\) (for a disk, \(l(t)=2\sqrt{R^2-t^2}\)). Integrating by parts on the compact interval \([0,R-\varepsilon]\) gives
\[
\begin{aligned}
 \int_0^{R-\varepsilon} l(t)\cos(2\pi t/R)\dd t
 &=\frac R{2\pi}l(R-\varepsilon)\sin(2\pi(R-\varepsilon)/R)\\
 &\quad+\frac R{2\pi}\int_0^{R-\varepsilon}(-l'(t))\sin(2\pi t/R)\dd t.
\end{aligned}
\]
The boundary term tends to zero because \(l\) is bounded; dominated convergence in both integrals gives
\[
 \int_0^R l(t)\cos(2\pi t/R)\dd t=\frac R{2\pi}\int_0^R(-l'(t))\sin(2\pi t/R)\dd t\le0.
\]
The inequality pairs \(t\in(0,R/2)\) with \(R-t\): their sines are opposite and \(-l'(R-t)\ge-l'(t)\ge0\) almost everywhere. Consequently a zero occurs by this frequency, so \(R\le 2\pi/\kappa<1.641\). At a shortest-radius point the supporting line is tangent to the inscribed radius-\(r\) disk and hence at distance \(r\); the perpendicular half-width is at most \(R\). The containing rectangle gives \(\pi\le4rR\), therefore \(r>0.470\).

Given \(l\le\rho\le h\) already established, take a trial value \(y\in(l,h)\setminus\{1\}\). If \(y<1\), assume for contradiction \(r\le y\), orient the shortest-radius direction horizontally and use the supporting strip to get
\[
 L(\theta)=l,\qquad U(\theta)=\min(h,y\sec\theta),
 \quad 0\le\theta\le\pi/2 .
\]
If \(y>1\), assume \(R\ge y\) and orient a longest-radius direction horizontally. The convex hull of the disk of radius \(l\) and \((y,0)\) is contained in the body; the line from \((y,0)\) tangent to the disk has normal angle \(\arccos(l/y)\). Hence
\[
 L(\theta)=l\sec(\max(0,\arccos(l/y)-\theta)),\qquad U(\theta)=h.
\]
Both radial bounds hold also at the reflected angle \(-\theta\); no mirror symmetry of \(\Omega\) is assumed.

For \(|\lambda|\le1\), nonnegative weights \(w_j\) summing to one, \(0\le j\le10\), define \(\phi_j=j\pi/20\) and
\[
 f(\theta,t)=\lambda(t^2-1)+
 \sum_{j=0}^{10}\frac{w_j}{2}\sum_{\pm}
 \int_0^t 2s\cos(k_0s\cos(\theta\pm\phi_j))\dd s.
\]
The first term has zero angular mean on \(t=\rho(\theta)\) by area normalization, and every weighted Fourier value is positive because \(k_0<\kappa\). The frequency symmetrization makes the integrand even in \(\theta\), while central symmetry gives period \(\pi\). Using the same radial envelope at \(\pm\theta\), it follows that
\begin{equation}\label{eq:envelopetest}
 0<\frac2\pi\int_0^{\pi/2}\max_{L(\theta)\le t\le U(\theta)} f(\theta,t)\dd\theta .
\end{equation}

\subsection{Finite integer certificate for the envelope integral}
The twelve weights per step (the area coefficient and eleven frequency weights) in \texttt{envelope.txt} are integers divided by \(10^8\); their feasibility is checked. For angular grid size \(N=8192\) and radial subdivision \(M=224\), the radial grid maximum at an angular node is within \(18(h-l)^2/(8M^2)\) of the continuous maximum. Indeed \(|f_{tt}|\le18\), as differentiating the integral gives \(2\cos(\cdot)-2t k_0\cos(\theta\pm\phi_j)\sin(\cdot)\), and the area term contributes at most two. Linear interpolation of a function with second derivative bounded by \(B\) has error at most \(B\) times the squared interval length divided by eight.

For the angular estimate consider any \(t(\theta)=(1-v)L(\theta)+vU(\theta)\), \(0\le v\le1\). Away from the upper-envelope cutoff kink, the secant segments satisfy \(|t'|<5.5, |t''|<39\), using \(l\ge 0.47,h\le1.641\). (For example a secant segment of value \(s\) with minimum \(l\) has \(|s'|=s\sqrt{(s/l)^2-1}\) and \(|s''|=s(2(s/l)^2-1)\).) The bounds on the partial derivatives of \(f\) are
\[
 |f_t|\le4h,\quad |f_{t\theta}|\le2k_0h^2<21,\quad
 |f_{\theta\theta}|\le2k_0h^3/3+k_0^2h^4/2<70 .
\]
They follow by differentiating under the positive integrals and applying \(|\sin|,|\cos|\le1\). Therefore the second derivative of the composed function is bounded by
\[
 70+42(5.5)+18(5.5)^2+4(1.641)(39)<1200.
\]
The lower envelope is \(C^1\) at its junction with the constant; the same second derivative bound holds in the weak sense there. At most one angular cell contains the upper-envelope kink. Every trial upper-envelope cutoff has \(y\ge 0.675\); on either side the secant derivative does not exceed \(1.641\sqrt{(1.641/0.675)^2-1}<3.65\). With \(|f_\theta|\le2k_0h^3/3\), the composed first derivative is bounded by 40 there. Interpolating first at each fixed \(v\) and then taking the supremum in \(v\), nonnegative interpolation weights allow each endpoint to use its own maximum. The normalized trapezoidal angular average incurs error at most \(1200\pi^2/(32N^2)+40\pi/(2N^2)\): on the single possible kink cell of length \(\Delta\theta=\pi/(2N)\), the pointwise error from linear interpolation is at most \(40\Delta\theta\), contributing at most \((2/\pi)\Delta\theta\cdot40\Delta\theta=20\pi/N^2\) to the normalized integral.

We record why the fixed-point arithmetic margin is sufficient. In \texttt{envelope.cpp}, each rational or computed quantity has denominator \(Q=2^{52}\). Products and the large accumulators use signed 128-bit intermediates (the GCC/Clang \texttt{\_\_int128\_t} extension); grid values use signed 64-bit integers. Each division to the grid truncates with error less than \(Q^{-1}\). Square root uses integer bisection giving the lower grid endpoint. The substitution \(\pi=3.14159265358979\) has error less than \(10^{-14}\), as follows from the alternating arctangent series in Machin's formula \(\pi/4=4\arctan(1/5)-\arctan(1/239)\). On \([-3.15,3.15]\) the cosine Taylor remainder beyond degree 34 is \(3.15^{36}/36!<10^{-21}\). In the recurrence for its terms, the first product has error \(<1/Q\) from the computed square, subsequent multipliers are at most \(10/12\) after the first term and at most \(1/3\) after the second. Using term magnitudes \(<5\), the term errors are bounded by \(9/Q\); together with the angle approximation this bounds the cosine and sine errors by \(10^{-13}\). For the envelope calculation the upper secant is needed only when \(\cos\theta>1/4\). The lower secant uses
\[
 \cos(\arccos(l/y)-\theta)=(l/y)\cos\theta+\sqrt{1-(l/y)^2}\sin\theta.
\]
The table has square-root argument with root greater than 0.3 on those steps. A branch comparison change within its input error can occur only near the matching point; the upper cutoff is continuous and the lower cutoff is tangent there. With denominators bounded below by 0.25, the resulting radial-node errors are bounded by \(10^{-11}\).

The radial integral is evaluated by its even Taylor expansion
\[
 t^2\sum_{j=0}^{20}\frac{(-4k_0^2)^j x^j}{(j+1)(2j)!}
     \sum_{q=0}^{10}\frac{w_q}2\sum_{\pm}\cos^{2j}(\theta\pm\phi_q),
 \qquad x=t^2/4.
\]
The omitted integral tail is bounded by \(3\cdot6.3^{42}/42!<10^{-12}\). The angle powers have error \(<5\cdot10^{-12}\); the scalar coefficient absolute sum is bounded by \(\cosh(7.67)<1200\). The coefficient recurrence has successive multiplier bounds \(15,3.34,1.5,0.86\) and thereafter \(0.56\); the error in \(4k_0^2\) is below \(40/Q\). Iterating the resulting absolute-error recurrence gives coefficient errors bounded by \(10^{-10}\) per term. With \(x<0.68\) in Horner evaluation, these errors, the radial-node errors and the rounding errors together are bounded by \(10^{-7}\) in the integral value. Represented quantities returned by the fixed-point helpers are checked against \(2000Q<2^{63}\). For clarity about intermediate ranges, two such integers have product at most \((2000Q)^2<2^{126}<2^{127}-1\). The multiplication helper divides by \(Q\) immediately; the coefficient recurrence likewise rescales before storing each output. The ordinary grid Horner sums fit in 64 bits: the coefficient absolute sum is less than \(1200\) (allowing the stated rounding errors), each angular average of powers has absolute value at most \(1+10^{-11}\), and \(0\le x<0.68\). Thus the absolute value of every partial Horner sum is below \(1201Q\). At the final node the sharper sum with the powers of \(x\) is bounded by \(\cosh(6.3)+1<275\), so \(t^2p+\lambda(t^2-1)\) also lies within \(1000Q\). In the cosine recurrence the partial sums are bounded by the absolute Taylor sum \(\cosh(3.15)+1<13\) in grid units. Neither of these 64-bit additions is near overflow. The unscaled angular accumulators multiply a grid value by an integer weight at most \(10^8<2^{27}\), and include at most 22 terms, so are below \(2^{95}\). The final trapezoid sum has total weight \(2N=2^{14}\) and terms below \(2000Q\), hence magnitude below \(2^{77}\); multiplying by \(10^9<2^{30}\) for the reported comparison still remains below \(2^{108}\), including the much smaller exact error-budget allowance. The integer square-root comparisons, divisions rescaled by \(Q\), and remaining index products are smaller. No multi-term sum of unrescaled products of two arbitrary \(2000Q\) operands is taken. The total angular and arithmetic budget is less than \(8\cdot10^{-6}\), and the radial interpolation error is separately included by exact integer upper rounding.

For each row the program accumulates the weighted trapezoidal sum of the grid maxima and its error allowance and checks strict negativity in integers, contradicting \eqref{eq:envelopetest}. Beginning with \((l,h)=(0.470,1.641)\), it updates the lower or upper bound according as \(y<1\) or \(y>1\). The 33 steps terminate at \((0.975,1.051)\), with the least negative reported upper bound still at most \(-13670\cdot10^{-9}\). The verified sequence is recorded in \texttt{envelope.out}. This proves \eqref{eq:annulus}.

\section{Polar curvature measures}
Use doubled angle \(x=2\theta\) on \(\T=\R/(2\pi\Z)\), with normalized length measure \(\sigma\) and expectation \(\E\) under \(\sigma\). Put \(h(x)=1/\rho(x/2)\), the support function of the polar body, \(a=\E h\), and \(g=1-h/a\). Distributionally \(4h''+h\) is a positive measure: the support function satisfies
\[
 h(x+2s)+h(x-2s)\ge2\cos(s)h(x).
\]
Indeed a point maximizing the original support functional at the central direction may be used as a competitor for both neighboring directions. Multiplying by a nonnegative smooth test function \(\varphi\), integrating and taking the second-difference limit as \(s\to0\) proves that \(4h''+h\) is a positive distribution. On the compact circle, positivity bounds its value on every real smooth test by its total mass times the supremum norm (compare to the two constant functions of opposite signs). The Riesz representation theorem gives a unique finite positive Borel measure of mass \(a=\E h>0\). Hence normalize it to probability by \(\dd\mu=(4h''+h)\dd\sigma/a\), interpreted distributionally, and define \(m_j=\int e^{-\mathrm i jx}\dd\mu(x)\), \(c_j=2/(4j^2-1)\), \(j\ge1\). The Fourier coefficient equation \((1-4j^2)\widehat h(j)=a m_j\) gives
\begin{equation}\label{eq:polar}
 g(x)=\Re\sum_{j\ge1}c_jm_j e^{\mathrm i jx},\quad
 \E g=0,\quad a^2=\E(1-g)^{-2},\quad u=1-h=ag-(a-1).
\end{equation}
The series is absolutely uniformly convergent since \(|m_j|\le1\), \(\sum_j c_j=1\) by telescoping. The identity for \(a\) follows from area \(\E\rho^2=1\); Jensen gives \(a\ge1\), and write \(e=a-1\). If \(m_p=1\), positivity implies the measure is supported where \(e^{-\mathrm i px}=1\); if also \(m_i=0\) for \(1\le i<p\), finite Fourier inversion gives the uniform weights at all roots. Conversely this measure characterizes the regular \(2p\)-gon up to scale by \eqref{eq:polar} (polar support is uniquely recovered from its coefficients), and scale from area. The function \(g\) for this body has increasing rearrangement
\begin{equation}\label{eq:gp}
 g_p(v)=1-\frac{\alpha_p\cos(\alpha_p v)}{\sin\alpha_p},
 \quad 0\le v\le1,\qquad\alpha_p=\pi/(2p).
\end{equation}
This follows from the support function of the regular polar polygon, equal on each sector to a constant times the cosine of the difference from its nearest vertex direction. The average of the sector cosine is \(\sin\alpha_p/\alpha_p\), which fixes the normalization. For \(p=6\) the reference is denoted \(g_*\), \(a_*\), \(G_j^*=\E g_*^j\); the folded coordinate \(v=|6x-\pi|/\pi\) after reducing \(6x\bmod2\pi\) is uniform on \([0,1]\).

\subsection{A convex-order interpolation from missing low moments}
For a real mean-zero function \(f\), write \(f\preceq q\) if for every measurable set of measure \(b\), its integral of \(f\) is no more than the integral of the largest \(b\)-fraction of values of \(q\), and their means agree. This implies \(\E\Psi(f)\le\E\Psi(q)\) for every convex \(\Psi\) on their common range: use the formula \(\E(f-t)_+=\sup_A\int_A(f-t)\dd\sigma\), then represent convex piecewise linear functions as affine functions plus nonnegative combinations of positive parts, and approximate.

\begin{lemma}[Convex-order interpolation]\label{lem:convexorder} If \(m_1=\cdots=m_{p-1}=0\), \(p\ge2\), and \(t=|m_p|\), then
\begin{equation}\label{eq:convex}
 g\preceq \frac{2t}{1+t}g_p+\frac{1-t}{1+t}g_{p+1}.
\end{equation}
Here the functions on the right are in the common increasing coordinate of \eqref{eq:gp}.\end{lemma}\begin{proof} Set \(f(z)=\sum_{j\ge1}m_jz^j\) on the unit disk. The Herglotz integral \(1+2f\) has strictly positive real part (see \cite{Duren}). Thus \(B=f/(1+f)\) maps the disk into itself and vanishes to order at least \(p\) at zero. The extended quotient \(B(z)/z^p\) has modulus at most one by repeated Schwarz lemma; its value at zero has modulus \(t\). Schwarz--Pick gives
\[
 |B(z)|\le K=r^p\frac{t+r}{1+tr}\qquad(|z|=r<1).
\]
For the Poisson kernel \(P_b(x)=(1-b^2)/|1-be^{\mathrm i x}|^2\), the function \(1+2\Re f(re^{\mathrm i x})=\Re((1+B)/(1-B))\) is the harmonic extension of \(P_K\) evaluated at the disk point \(B(re^{\mathrm i x})/K\) (when \(K=0\), use its limiting constant). At a boundary point \(|B(re^{\mathrm i x})|=K>0\), \(P_K\) is continuous since \(K<1\), so the harmonic extension is evaluated by its continuous boundary value, equivalently its radial limit. The averaging kernel there is point mass at the corresponding boundary angle. The pushforward averaging kernel preserves uniform angle measure, since every positive-order analytic moment of \(B(re^{\mathrm i x})/K\) averages to zero, as follows from holomorphy and the zero at zero. Therefore integrating over any set of measure \(b\) produces an integral of \(P_K\) against a density between zero and one of total mass \(b\); this is at most its largest \(b\)-fraction integral.

For a centered arc \([-\beta,\beta]\), \(0<\beta<\pi\), its normalized mass is
\[
 M(y)=\frac2\pi\arctan\left(\frac{1+y}{1-y}\tan\frac\beta2\right).
\]
The derivative with respect to \(y/(1+y)\) is a positive constant times \((1+y)^2/(1-2y\cos\beta+y^2)\), which is nondecreasing for \(0\le y<1\) by differentiation (the derivative of the displayed ratio has numerator \(2(1+y)(1-y)(1+\cos\beta)\ge0\)). Hence \(M\) is convex in that variable. For \(A=r^{p+1},C=r^p\) we have \(A\le K\le C\); the interpolation weight for \(M(C)\) is
\[
 \frac{K-A}{C-A}\frac{1+C}{1+K}
 =\frac{t(1+r)(1+r^p)}{1+r^{p+1}+t(r+r^p)}\le\frac{2t}{1+t},
\]
where cross multiplication reduces to \((1-r)(1-r^p)(1-t)\ge0\). The function \(M\) is increasing. Subtract one from the Poisson integrands, use \(r=s^2\), and integrate with weight \((s^{-2}-1)/2\), using \(c_j=\int_0^1(s^{-2}-1)s^{2j}\dd s\), which follows by integrating the two powers. The centered arcs maximizing each Poisson kernel of a given frequency family have the same increasing rearrangement, independent of \(s\); integrating these rearrangements yields \(g_p,g_{p+1}\). This proves \eqref{eq:convex}.\end{proof}

For a general \(\mu\), write \(H_p=\Re\sum_{j\ge p}c_jm_j e^{\mathrm i jx}\), \(L=1+2\sum_{j<p}|m_j|\). The measure
\[
 \dd\nu=L^{-1}\{\dd\mu+
 (L-1-2\Re\sum_{j<p}m_j e^{\mathrm i jx})\dd\sigma\}
\]
is positive of mass one by the triangle inequality. Its first \(p-1\) moments vanish and higher moments are divided by \(L\). Applying \eqref{eq:convex} to \(\nu\) yields
\begin{equation}\label{eq:generalconvex}
 H_p\preceq L\left(\frac{2|m_p|}{L+|m_p|}g_p+
                   \frac{L-|m_p|}{L+|m_p|}g_{p+1}\right).
\end{equation}
This controls extrema and absolute moments. Its use for signed third moments is not automatic, because \(x^3\) is not convex on the entire real line; a separate correlation estimate is needed.

\section{Block correlations and signed moments}
For \(H_p\) and \(Z_s=\sum_{j\ge p}c_js^{2j}m_j e^{\mathrm i jx}\), expansion of the cube under normalized length gives the identity
\begin{equation}\label{eq:cubic}
 \E H_p^3=\frac34\Re\sum_{j,k\ge p}c_jc_k c_{j+k}m_jm_k\overline{m_{j+k}}
 =\frac34\int_0^1(s^{-2}-1)\Re\int Z_s^2\dd\mu\dd s .
\end{equation}
In the expansion of \((f+\bar f)^3/8\) only terms with two positive and one negative frequencies, and their conjugates, have constant coefficient. The second identity follows from the moment representation of \(c_{j+k}\) and the definition of \(m_{j+k}\). Absolute convergence justifies the exchanges. For a consecutive block \(I\), let \(V_I\) map the coefficient vector to its polynomial spanned by \(e^{\mathrm i jx}\), \(j\in I\), in \(L^2(\mu)\); let \(G_I=V_I^*V_I\), and \(D_I=\operatorname{diag}(c_js^{2j})\). Then
\[
 Z_{s,I}=V_ID_IV_I^*1,\qquad
 \norm{Z_{s,I}}_{2,\mu}\le\norm{D_I^{1/2}G_ID_I^{1/2}},\qquad
 \sum_{j\in I}c_j^2|m_j|^2\le\norm{D_I(1)G_ID_I(1)} .
\]
The first inequality uses \(\norm1_{2,\mu}=1\) and equality of the nonzero spectra of \(WW^*\) and \(W^*W\) with \(W=V_ID_I^{1/2}\). The second follows by applying \(D_I(1)V_I^*\) to the unit vector 1. Summation over blocks bounds \(\norm{Z_s}_{2,\mu}\), whose square bounds the absolute integral in \eqref{eq:cubic}.

When the first \(p-1\) moments vanish, partition into consecutive blocks \(bp,\ldots,bp+p-1\), \(b\ge1\). Their Gram matrices are identities; the largest weight on each block is its first. Therefore
\[
 \E g^2\le\tfrac12\sum_{b\ge1}c_{bp}^2=\int_0^1g_p(v)^2\dd v,\qquad
 \E g^3\le\tfrac34\sum_{b,d\ge1}c_{bp}c_{dp}c_{(b+d)p}
            =\int_0^1g_p(v)^3\dd v .
\]
Both equalities are attained for the uniformly distributed \(p\)-th roots. For the second moment, equality forces \(|m_p|=1\) from the first block's strictly decreasing weights and its coefficient square sum at most one. For the third, equality in the integrated upper bound requires equality of the first-block norm bound at almost every \(s\), which, by strict decrease of \(c_js^{2j}\) and Parseval on that block, likewise forces \(|m_p|=1\). Thus either equality specifies a rotated uniform \(p\)-root measure in this missing-moment class.

\subsection{Positive moment weights and the fourth moment}
We give the more general correlation lemma used for the numerical proof. Let \(c_j=\int_0^1 r^j\dd\eta(r)\) for a nonnegative measure \(\eta\), \(j\ge p\), \(\sum_{j\ge p}c_j<\infty\), and define
\[
 a_j=c_jm_j,\quad f=\sum_{j\ge p}a_je^{\mathrm i jx},\quad H=\Re f,\quad
 w_i=\sum_{j\ge p}a_j\bar a_{j+i},\quad Z_r=\sum_{j\ge p}a_jr^je^{\mathrm i jx}.
\]
Use bounds \(l_j\ge|m_j|\) and \(B_n\) for the Gram norm of any \(n\) consecutive powers. The operator
\[
 T_r h=\sum_{j\ge p}c_jr^j\langle h,e^{\mathrm i j\cdot}\rangle_\mu e^{\mathrm i jx}
\]
is positive and \(Z_r=T_r1\), with inner product linear in its first argument. Suppose \(\norm{Z_r}_{2,\mu}\le L(r)=\sum_k L_kr^k\) and \(\norm{T_r}\le M(r)=\sum_k M_kr^k\) have nonnegative coefficients. Since \(w_m=\int r^m\langle Z_r,e^{-\mathrm i\, m\cdot}\rangle_\mu\dd\eta(r)\), centering the positive operator by \(M(r)I/2\) leaves a remainder of norm \(\le M(r)/2\). A one-vector evaluation gives the first bound below; evaluation on consecutive powers has analysis-operator norm at most \(\sqrt{B_n}\) by its Gram matrix. Apply that to the centered operator for the second bound and directly to \(Z_r\) for the third:
\begin{align}
 |w_i|&\le\tfrac12(1+l_i)\sum_k M_k c_{k+i},\label{eq:wone}\\
 \Big(\sum_{i=1}^{p-1}|w_i|^2\Big)^{1/2}
 &\le\tfrac12(\sqrt{B_{p-1}}+\norm{(l_i)_{i<p}}_2)
                   \sum_k M_k c_{k+1},\label{eq:wlow}\\
 \sum_{i=d}^{d+n-1}|w_i|^2&\le B_n(\sum_k L_kc_{k+d})^2.\label{eq:whigh}
\end{align}
In the group estimates we used \(r^i\le r^d\) for \(i\ge d\), and Minkowski's inequality for the integral of a finite Euclidean vector. Exchanges are justified by absolute summability of \(c_j\) or by the summable nonnegative majorants. These bounds use separately the operator norm and the norm of its image of the vector 1.

Write \(U=\E|f|^4\). Parseval on \(|f|^2\), and expansion of \((f+\bar f)^4/16\), yield
\[
 U=w_0^2+2\sum_{i\ge1}|w_i|^2,\qquad
 \E H^4=\tfrac38U+\tfrac12\Re\sum_{i\ge2p}w_i\widehat{f^2}(i).
\]
The terms with three positive frequencies and one negative give the latter sum, while equal-sign quartics vanish in the mean. If \(\overline{U}\ge U\) and \(W_d\ge\sum_{i=d}^{d+p-1}|w_i|^2\), let \(W=\sum_{b\ge2}W_{bp}\). The last contribution is at most \(\frac12\sqrt{\overline{U} W}\) by Cauchy--Schwarz and Parseval on \(f^2\). Alternatively for \(q_0\ge q_1>0\), apply \(2|ab|\le q|a|^2+|b|^2/q\) with \(q=q_0\) in the first block (and only use the refined negative coefficient for its first term), \(q=q_1\) thereafter, to bound it by
\begin{equation}\label{eq:quartic}
 \tfrac14\left(\overline{U}/q_1+(1/q_0-1/q_1)|a_p|^4+
 q_0W_{2p}+q_1\sum_{b\ge3}W_{bp}\right).
\end{equation}
The improvement follows from \(\widehat{f^2}(2p)=a_p^2\); replacing the remaining inverse coefficient in the first block by the larger \(1/q_1\) preserves an upper bound. Thus a lower bound on \(|a_p|\) can be used in the negative correction.

\subsection{Explicit block bounds}
The row-sum estimate gives
\[
 B_n=1+\max_{0\le b<n}\left(\sum_{i=1}^b l_i+\sum_{i=1}^{n-1-b}l_i\right).
\]
If a length-\(p\) block starts at \(j\), set \(d_i=c_{j+i}/c_j\) and
\[
 \Lambda(h)=\frac{1+B_{p-1}d_1^h+
       \sqrt{(1-B_{p-1}d_1^h)^2+4\sum_{i=1}^{p-1}d_i^h l_i^2}}2 .
\]
For the operator bound one may use \(c_j\min(B_p,\Lambda(1))r^j\); the block energy \(\sum_{i=0}^{p-1}|a_{j+i}|^2\) is at most \(c_j^2\min(B_p,\Lambda(2))\). To see the refined bound, separate the first coordinate of the weighted Gram matrix. Its first diagonal is one, the remaining block has norm at most \(B_{p-1}d_1^h\) by monotonicity (\(1\ge d_1\ge\cdots\ge d_{p-1}>0\) from \(c_j=\int_0^1r^j\dd\eta(r)\) with \(\eta\ge0\)), and the first off-diagonal row has norm at most \((\sum d_i^hl_i^2)^{1/2}\). A unit vector separated into lengths for first coordinate and remaining components gives the two-by-two upper quadratic form with matrix
\[
 \begin{pmatrix}1&(\sum_{i=1}^{p-1}d_i^hl_i^2)^{1/2}\\
 (\sum_{i=1}^{p-1}d_i^hl_i^2)^{1/2}&B_{p-1}d_1^h\end{pmatrix},
\]
whose largest eigenvalue is \(\Lambda(h)\). The coarse bound is \(B_p\) because the weights are at most one. For the norm at \(r\) use \(r^{j+i}\le r^j\); for the energy use the corresponding coefficient analysis operator on 1.

If \(u_0\le|m_j|\le v_0\), covariance with the centered power \(e^{-\mathrm i jx}-m_j\) implies
\[
 \sum_{i=1}^{p-1}(|m_{j+i}|-v_0l_i)_+^2\le B_{p-1}(1-u_0^2).
\]
Indeed these correlations are inner products against the indicated powers; the triangle inequality bounds their absolute values below by the left summands before squaring, and their squared aggregate is bounded by the Gram operator norm times the squared centered norm. If \(y_i=|m_{j+i}|\), the separate first-coordinate expansion therefore gives the sharper bounds
\begin{align*}
 \norm{Z_{r,I}}_{2,\mu}
 &\le c_jr^j\sqrt{v_0^2+2v_0\sum_{i=1}^{p-1}d_il_iy_i+
                              B_{p-1}\sum_{i=1}^{p-1}d_i^2y_i^2},\\
 \sum_{i=0}^{p-1}|a_{j+i}|^2&\le c_j^2(v_0^2+\sum_{i=1}^{p-1}d_i^2y_i^2).
\end{align*}
They are used in the first block of each decomposition only, without changing the previously established operator norm.

To compute upper bounds for the residual quadratic optimization, let \(u_i,w_i,v_i,h_i\ge0\) and assume \(0\le y_i\le h_i\), \(\sum_i(y_i-v_i)_+^2\le H\). For any \(\tau>0\),
\begin{align}\label{eq:trust}
 \sum_i(u_iy_i^2+2w_iy_i)
 &\le\tau H+\sum_i\big[u_iv_i^2+2w_iv_i\notag\\
 &\quad+\max_{0\le z\le(h_i-v_i)_+}
 ((u_i-\tau)z^2+2(u_iv_i+w_i)z)\big].
\end{align}
Put \(z=(y_i-v_i)_+\), increase \(y_i\) to \(v_i+z\), expand the square, and bound the sum \(\tau\sum z^2\) by \(\tau H\). Each remaining one-dimensional maximum is at the upper endpoint for nonnegative quadratic coefficient, or at the minimum of that endpoint and the concave parabola's vertex otherwise. This certifies any positive trial multiplier, so the program's ordinary floating selection of a positive trial multiplier does not enter the correctness argument: it is used as an exact point interval \([\tau,\tau]\) before outward-rounded evaluation of the upper bound.

\section{Radial Fourier integrals and the dodecagon benchmark}
Let \(y\) be twice the physical frequency angle, \(F(y)=\pi^{-1}\int_\Omega e^{\mathrm i k z\cdot(\cos(y/2),\sin(y/2))}\dd z\). Write its normalized angle Fourier coefficients as \(F_j\), so \(F=F_0+2\Re\sum_{j\ge1}F_j e^{\mathrm i jy}\). With \(u=1-h\) from \eqref{eq:polar}, put
\begin{align*}
 D_*&=2J_1(k)/k,\qquad d_j=2J_{2j}(k),\\
 G(u)&=\int_1^{1/(1-u)}2r[J_0(kr)-J_0(k)]\dd r,\\
 P_j(u)&=\int_1^{1/(1-u)}\frac{rJ_{2j}(kr)}{J_{2j}(k)}\dd r.
\end{align*}
Expanding the plane wave using the Bessel series \cite{Watson} (or multiplying the two exponential series in \(\cos\theta\)) and integrating radially gives
\begin{equation}\label{eq:radial}
 F_0=D_*+\E G(u),\qquad
 F_j=(-1)^j d_j\widehat{P_j(u)}(j)\quad(j\ge1).
\end{equation}
Odd angular terms vanish by central symmetry; the constant-radius part of the nonzero coefficients vanishes, and the integral of the constant \(J_0(k)\) in the zeroth coefficient has no change by the area condition. The disk reference equals \(2J_1(k)/k\) by the Bessel derivative identity \((rJ_1(kr))'=krJ_0(kr)\).

The prior theorem and Table 1 of \cite{GGLLP} identify the reference frequency, but it can also be checked independently as follows. The circumradius of the area-\(\pi\) dodecagon is \(R_*=\sqrt{\pi/3}\), as the triangular decomposition of its area is \(6R_*^2\sin(\pi/6)=3R_*^2\). Its inradius is \(R_*\cos(\pi/12)\). Thus \(0.988<\rho_*<1.024\). Pointwise \(|\rho_*^2-1|\le\max(1-0.988^2,1.024^2-1)<0.049\), so radial integration gives \(\pi^{-1}|P\triangle\mathbb D|=(2\pi)^{-1}\int_0^{2\pi}|\rho_*^2-1|\dd\theta<0.049\). For the disk transform \(D(r)=2J_1(r)/r\), \(D'(r)=-2J_2(r)/r\). The alternating power series on \(0<r\le3.832\) gives, writing \(w=r^2/4\),
\[
 J_2(r)\ge(r^2/8)(1-w/3+w^2/24-w^3/360)>0.20 r^2/8.
\]
The polynomial \(1-w/3+w^2/24-w^3/360\) is strictly decreasing, since its derivative is \(-((w-5)^2+15)/120<0\). For \(0<r\le3.832\), the variable \(w=r^2/4\le3.671056<3.672\); the polynomial at \(w=3.672\) equals \(1955893/9765625>0.2002>0.20\). The successive omitted alternating terms decrease in modulus since their ratio is \(w/(m(m+2))<1\) for \(m\ge4\). Also \(D(3.5)>0.078\) by truncation to the fifth alternating term after the constant. Therefore the dodecagon transform is positive through frequency 3.5 (disk lower bound minus 0.049) and has radial derivative \(<-0.12\) on \([3.5,3.832]\) in every direction: the derivative error from the symmetric difference is at most \(1.024\cdot 0.049\), while the disk derivative is \(<-0.05r\).

Take an outward edge normal; the vertex projections on it are \(x_j=R_*\cos((2j-1)\pi/12)\). Every central triangle has equal area. For the normalized transform in that direction, substitution of its two barycentric coordinates and integration of the even Taylor polynomial gives
\[
 \frac16\sum_{j=0}^{11}\sum_{b=0}^{20}\frac{(-1)^b r^{2b}}{(2b+2)!}
            \sum_{i=0}^{2b}x_j^i x_{j+1}^{2b-i}+E,
 \qquad |E|\le3.93^{42}/42!<10^{-25}.
\]
Each of the twelve central triangles has normalized area \(1/12\), while the standard simplex has area \(1/2\), giving the factor \(1/6\). The integral of the monomial \(s^i t^{2b-i}\) on the standard simplex \(s,t\ge0,\ s+t\le1\) is \(i!(2b-i)!/(2b+2)!\), canceling the binomial coefficients and the factorial in the cosine series. In \texttt{analytic.py}, the reference vertex coordinates are computed by radicals with outward square-root rounding; this sum gives strict endpoint signs at 3.831712243963 and 3.831712243964. The derivative bound above yields its unique normal zero \(k\) in that interval. At this value the dodecagon transform has only Fourier frequencies divisible by six and real coefficients, by rotation and reflection. The bounds below give
\[
 F_6\ge d_6\{\alpha_6 c_6/2-\beta_6G_2^*
                 -|\gamma_6|\sqrt{G_2^* G_4^*}-184G_4^*\}>4\cdot10^{-8},
 \qquad \sum_{b\ge2}b^2|F_{6b}|<10^{-15}.
\]
The first follows from the expansion in \eqref{eq:pj}; the second follows from the Bessel factorial bound used in \eqref{eq:highF} below, or the derivative tail in the local-tail estimates. As \(F=0\) at the normals \(e^{6\mathrm i y}=-1\), the elementary inequality \(|\cos(6by)-(-1)^b|\le b^2(1+\cos6y)\) proves
\begin{equation}\label{eq:anglegap}
 F_*(y)\ge7\cdot10^{-8}(1+\cos6y).
\end{equation}
The inequality for cosine follows from \(1-\cos(bz)\le b^2(1-\cos z)\), with \(z=6y-\pi\), itself obtained from \(|\sin(bz/2)|\le b|\sin(z/2)|\) by telescoping complex powers. Radial monotonicity and positivity at lower frequencies prove \(k=\kappa(P)\); in particular
\begin{equation}\label{eq:krange}
 3.831712243963<k<3.831712243964.
\end{equation}
The normal benchmark is used with the same convention as \cite{GGLLP}; no claim of novelty is made for the value or direction alone.

Fix \(k\) in this verified interval from now on. Rotate to make \(m_6=m\) real nonnegative (if zero choose any orientation), and set \(\delta=1-m\). Define the contact average
\[
 T=F_0+2\sum_{b\ge1}(-1)^b\Re F_{6b},
\]
the mean of \(F\) at the six contact directions \(e^{6\mathrm i y}=-1\). For \(P\) it equals zero, and \(a_*=\frac{\sin h_0}{h_0}\sqrt{\tan h_0/h_0}\), \(h_0=\pi/12\), by integrating the squared reciprocal support function in its sector.

\subsection{Certified constants and truncation}
Under the annulus \eqref{eq:annulus}, one can use \(-0.026\le u\le 0.049\). The following bounds are exact rational endpoints of outward interval computations:
\begin{align}
 -1.31890\cdot10^{-6}&<D_*<-1.31889\cdot10^{-6},\notag\\
 G(u)&=A_2u^2+A_3u^3+R_4(u),\notag\\
 0<A_2<10^{-5},\quad 1.97112&<A_3<1.97114,
 \quad 6u^4\le R_4(u)\le7.65u^4.\label{eq:Gbounds}
\end{align}
Also \(P_j(u)=u+b_j u^2+O_j(u^3)\), with \(|O_j(u^3)|\le Z_j|u|^3\), and \(b_j\) within the \(\beta_j\) range below. For \(e=a-1\in[0,0.0004]\), let
\begin{equation}\label{eq:pj}
 p_j(s)=P_j(as-e)=p_j(0)+\alpha_js+\beta_js^2+\gamma_js^3+R_j(s).
\end{equation}
On \(-0.026\le s\le 0.050\), the bound \(|R_j(s)|\le Z_{4,j}|s|^4\) holds and \(0.995<\alpha_j<1.001\) (replace the lower endpoint by 0.993 for \(j=6,7\)); on \(|s|\le 0.025\), \(|R'_j(s)|\le Z'_{4,j}\). The table lists the remaining endpoints:
\begin{center}\footnotesize
\begin{tabular}{ccccccc}
\toprule
\(j\)&\(d_j\) interval&\(Z_j\)&\(\beta_j\) interval&\(\gamma_j\) interval&\(Z_{4,j}\)&\(Z'_{4,j}\)\\
\midrule
1&0.80551--0.80552&2.6&0.499--0.503&-2.117--(-2.102)&8&0.0006\\
2&0.51123--0.51124&5.5&2.645--2.654&4.895--4.913&8&0.0006\\
3&0.079806--0.079807&13&3.923--3.940&11.197--11.253&30&0.0022\\
4&0.0059359--0.005936&22&5.051--5.079&18.472--18.583&64&0.0046\\
5&0.00026175--0.00026176&34&6.124--6.162&26.932--27.119&114&0.008\\
6&0.000007676--0.000007677&46&7.167--7.218&36.64--36.926&184&0.012\\
7&0.0000001609--0.000000161&62&8.193--8.259&47.62--48.033&280&0.017\\
\bottomrule
\end{tabular}
\end{center}
The reference moments satisfy
\begin{equation}\label{eq:Gstar}
 \begin{gathered}
 0.0001057677<G_2^*<0.0001057678,\quad
 6.908508\cdot10^{-7}<G_3^*<6.908509\cdot10^{-7},\\
 2.390351\cdot10^{-8}<G_4^*<2.390352\cdot10^{-8}.
 \end{gathered}
\end{equation}
The \(L^4\)-norms of \(g_p\) for \(p=4,5,6\) are below 0.028184, 0.017952, 0.012435, respectively. For \(g_5\) the range is within \((-0.01665,0.03312)\), and for \(g_6\) within \((-0.01152,0.02296)\).

Here are the analytic error bounds underlying \texttt{analytic.py}. Intervals have denominator \(10^{92}\); additions are exact on that grid, products and reciprocals rounded out by integer division, square roots by integer square root. Machin's formula using 80 terms of each arctangent gives the \(\pi\) enclosure (remainder \(<10^{-88}\)); the half-angle trigonometric evaluations use 33 alternating terms (tail \(<10^{-87}\)). For
\[
 B_n(u)=(1-u)^{-3}J_n(k/(1-u)),
\]
the coefficient of \(u^i\) is obtained from the Bessel power term \((-1)^j(k/2)^{n+2j}/(j!(n+j)!)\) times \(\binom{n+2j+2+i}{i}\). For \(0\le i\le44,0\le n\le14\), after bounding \(k/2<2\), the term at \(j=64\) is below \(10^{-97}\) and the subsequent ratios are below 0.004. Use a uniform bound \(10^{-78}\) for this omitted tail. Integration of these series yields the radial primitives (the constant \(G'(0)=0\) exactly). On complex \(|u|=1/2\), \(|1-u|\ge1/2\) and \(|k/(1-u)|\le2k\). The angular Bessel integral gives \(|J_n(z)|\le e^{|z|}\) for integer \(n\) (take absolute values under the integral), hence \(|B_n|\le8\exp(2k)<18000\). Cauchy's bound on each coefficient therefore gives \(18000\cdot2^i\) before normalization by \(J_n(k)\); after it use \(3\cdot10^{11}2^i\) for \(j\le7\). The tail at orders above 44, including up to four derivatives after shifting \(u=as-e\), is less than \(10^{-12}\) on the specified interval, since it is bounded by
\[
 3\cdot10^{11}\sum_{i>44}2^i(i+1)^4(1.001)^4(0.052)^{i-4}.
\]
The same bound works for the quotients of Taylor remainders after their first terms are removed. The residual scalar polynomials are evaluated by interval Horner, with 128 closed subintervals when needed to maintain precision after analytic cancellation. These are sufficient to give the table and \eqref{eq:Gbounds}, with the normal-root signs checked independently. For the folded-coordinate formulas, products and power-series compositions are truncated at order 84. On \(|v|\le2\), \(|u_{g_*}|,|g_*|<0.16\), so the Bessel series and \(|\cos(\pi v)|\le\cosh(2\pi)\) bound the retained composed functions by \(10^6\); Cauchy's bounds give an order-84 tail at most \(10^6/2^{84}\) and third-derivative tail less than \(10^{-12}\) on \([0,1]\). For \(g_p^j\) one may use the smaller uniform complex-circle bound 1, giving error below \(10^{-22}\) in its integrated moments. The interval program applies these allowances explicitly before comparing rational endpoints.

\section{Comparing contact averages at fixed area}
\begin{proposition}[Contact-average estimates]\label{prop:contact} Assume \(-0.022\le g\le 0.031\), \(0\le e\le 0.0004\), and put \(A=1.95,B=7.7\). If \(H=H_6\), the middle assertion below also assumes \(|H|\le 0.025\).
\begin{align}
 T&\le A(\E g^3-G_3^*)+B(\E g^4-G_4^*)+0.729\cdot10^{-6}\delta,\label{eq:T1}\\
 T&\le A(\E g^3-G_3^*)+4B\E[g^3(g-H)]+0.029\E(H-g_*)^2,\label{eq:T2}\\
 T&\le 0.25\E(g-g_*)^2.\label{eq:T3}
\end{align}
\end{proposition}
\begin{proof}

Set \(u_s=1-a_*(1-s)\), and introduce an area multiplier \(\lambda\) through
\begin{align*}
 W(x,s)&=G(u_s)+2\sum_{m\ge1}(-1)^m d_{6m}P_{6m}(u_s)\cos(6mx)\\
          &\quad-\lambda[(1-u_s)^{-2}-1],\
 P(x,s)&=\partial_s W(x,s).
\end{align*}
The multiplier is chosen to satisfy \(\E(1-g_*)P(x,g_*)=0\). The contribution of the area term in this mean is \(-2\lambda a_*^{-2}\E(1-g_*)^{-2}=-2\lambda\), so the multiplier is exactly half the corresponding mean without its area term. In \texttt{analytic.py} it is calculated by outward intervals. With \(q=a/a_*-1\), the actual radius term corresponds to \(s=g-q(1-g)\); the area terms vanish on averaging both actual and reference values. As the dodecagon contact average is zero,
\[
 T=\E[W(x,g-q(1-g))-W(x,g_*)].
\]
On \(-0.023\le s\le 0.033\), the derivative estimates are
\begin{equation}\label{eq:slopes}
 |P_s|/2\le 0.245,\qquad
 |P-(1-s)P_s+A(2(1-s)^{-3}-2)|\le 0.052.
\end{equation}
The interval loop evaluates the nonoscillatory part and includes the absolute value of the cosine coefficient. The remaining higher frequencies in \(P\) are bounded by the Bessel tail: \(|J_n(w)|\le(|w|/2)^n\exp(|w|^2/(4n+4))/n!\), directly from the factorial ratio in the Bessel series. Here \(|w|<3.97\) on the real interval, \(n\ge24\); the tail with its first derivative (using \(J_n'=(J_{n-1}-J_{n+1})/2\)) is below \(10^{-12}\). The program checks the upper derivative values and the corresponding lower interval values; the verified interval for \(P_s/2\) lies within \([-0.11782,0.24349]\) before enlarging to \eqref{eq:slopes}. All area and radial parameters are in the specified ranges.

Write \(X=\norm{g-g_*}_2\). With \(Q(s)=(1-s)P(x,s)\), the second derivative inequality in \eqref{eq:slopes} bounds \(Q'(s)-A(2(1-s)^{-3}-2)\) in absolute value by 0.052. Integrate from \(g_*\) to \(g\) pointwise, then average. The primitive of \(2(1-s)^{-3}-2\) is \((1-s)^{-2}-2s\), so using \(\E g=\E g_*=0\) and \eqref{eq:polar},
\[
 -q\E[(1-g)P(x,g)]\le -A a_*^2(2+q)q^2+0.052|q|X.
\]
The first inequality of \eqref{eq:slopes} gives the Taylor error at most \(0.245(1.022)^2q^2\) from shifting by \(-q(1-g)\); the shifted interval lies within \([-0.023,0.033]\), since \(a\in[1,1.0004]\), \(a_*\in(1,1.0004)\) imply \(|q|\le 0.0004\) and \(|q(1-g)|\le 0.0004(1.022)<0.00041\). The negative quadratic coefficient after Taylor error is at least \(1.95(1.9996)-0.245(1.022)^2>3.64\). Completing the square, the combined upper error is bounded by \(0.052^2X^2/(4\cdot3.64)<0.00020X^2\).

The interval verifier further gives
\[
 P_s(x,s)/2-3As-6Bs^2\le-0.00030\qquad(-0.022\le s\le 0.031).
\]
Thus Taylor expansion of \(W-As^3-Bs^4\) at \(g_*\) bounds it by its tangent minus \(0.00030(g-g_*)^2\), which absorbs the preceding area correction. Define
\[
 R_\vartheta(x)=P(x,g_*)-3Ag_*^2-4\vartheta g_*^3,\qquad
 K_n(\vartheta)=c_{6n}\widehat{R_\vartheta}(6n),\quad \vartheta\in\{0,B\}.
\]
The linear tangent term is \(\E R_B(g-g_*)=-\sum_{n\ge1}K_n(B)(1-\Re m_{6n})\) by orthogonality, since \(R_B\) has only cosine frequencies divisible by six. The required sign bounds are
\begin{equation}\label{eq:Ksign}
 K_n(B)<0,\qquad\sum_{n\ge1}n^2K_n(B)>-0.729\cdot10^{-6},\qquad K_n(0)>0.
\end{equation}
To justify the infinite signs, in the folded coordinate write \(R_\vartheta=r(v)\). It is even at \(v=0\), hence \(r'(0)=0\), and twice integrating by parts gives
\[
 \widehat{R_\vartheta}(6n)=(-1)^n\int_0^1r(v)\cos(n\pi v)\dd v
 =\frac{r'(1)-(-1)^n\int_0^1r''(v)\cos(n\pi v)\dd v}{(n\pi)^2}.
\]
The first three coefficients are directly enclosed by integer intervals. A further integration by parts bounds the integral in the numerator by \(\int_0^1|r'''|/(n\pi)\); interval evaluation on 512 pieces verifies \(\int_0^1|r'''|/(4\pi)<|r'(1)|\), establishing the sign of the endpoint derivative for all \(n\ge4\). The omitted Bessel tail on the complex 0.1-neighborhood of \([0,1]\) has \(|w|<4.05\) and \(|\cos(m\pi v)|\le e^{0.1m\pi}\); the series starting at \(n=24\) with increments 12 is below \(2\cdot10^{-15}\). Cauchy derivative bounds on the real line are below \(10^{-12}\) and \(10^{-9}\) at first and third order respectively. When integrating the first three Fourier coefficients, the degree-140 cosine tail is bounded by \((3\pi)^{142}/142!<10^{-100}\); the degree-84 composition bounds from Section 5 are included. Finally \(n^2c_{6n}=(2+c_{6n})/144\), and summing the Fourier series at \(v=1\) gives
\[
 \sum_{n\ge1}n^2K_n(\vartheta)=\bigl(\E(g_*R_\vartheta)+r(1)-\E R_\vartheta\bigr)/144 .
\]
Absolute convergence follows from the two integrations by parts. These are the checks in \texttt{regular} of \texttt{analytic.py}; the enclosed sum at \(\vartheta=B\) is within \((-7.273,-7.272)\cdot10^{-7}\). This proves \eqref{eq:Ksign}.

The inequality \(1-\cos(n\theta)\le n^2(1-\cos\theta)\) gives \(1-\Re m_{6n}\le n^2\delta\). Thus the tangent term is at most \(0.729\cdot10^{-6}\delta\); this proves \eqref{eq:T1}. For \eqref{eq:T2}, convexity of \(s^4\) gives \(\E g^4\le\E H^4+4\E[g^3(g-H)]\). Taylor at \(g_*\) with both \(|H|,|g_*|\le 0.025\) bounds
\[
 \E H^4-G_4^*\le4\E g_*^3(H-g_*)+6(0.025)^2\E(H-g_*)^2 .
\]
The added linear term cancels the cubic term of \(R_B\) in the tangent, because \(g_*^3\) has only multiples of six and \(H-g\) has none. The resulting tangent involving \(R_0\) is nonpositive by \eqref{eq:Ksign}; \(6B(0.025)^2<0.029\), proving \eqref{eq:T2}. For \eqref{eq:T3}, instead use \eqref{eq:slopes} directly at \(g_*\); the Taylor error including area is less than \(0.25X^2\). The remaining linear term from \(P(x,g_*)=R_0+3Ag_*^2\) is nonpositive: \(K_n(0)>0\) and the nonnegative Fourier coefficients of \(g_*\) yield nonnegative coefficients for \(g_*^2\), while \(\Re m_{6n}\le1\). This proves all three estimates.\end{proof}

\section{Nonnegative trigonometric polynomials with preserved contacts}
\begin{lemma}[Contact-preserving nonnegative folding]\label{lem:fold} Suppose \(F(y)\ge0\), \(F=F_0+2\Re\sum_{n\ge1}F_nz^n\), \(z=e^{\mathrm i y}\), \(\sum n^2|F_n|<\infty\), and contact points are \(z^p=-1\) with \(p\ge3\). Put \(T=p^{-1}\sum_{z^p=-1}F\). There is a nonnegative trigonometric polynomial \(D\) of degree at most \(p\), agreeing in value and first angle derivative at these points, with
\begin{equation}\label{eq:fold}
 D_0-2\Re D_p=T,\quad
 T\ge2r|D_{p-1}|-2r^2\Re D_p\ (0\le r\le1),\quad
 |D_j|\le\sqrt{2D_0T}\ (1\le j<p).
\end{equation}
\end{lemma}\begin{proof}
Keep frequencies up to \(p\) and for \(n=pb+i>p\), \(0\le i<p\), replace \(z^n\) by \((-1)^b z^i\{(b+1)+bz^{-p}\}\) along with its conjugate. For \(|w|=1\),
\[
 |w^b-1+b(\bar w-1)|
 \le|w-1|\sum_{j=0}^{b-1}|w^j-\bar w|
 \le b(b+1)(1-\Re w).
\]
The first identity expands the power difference and uses \(\bar w-1=-(w-1)\bar w\); the second uses telescoping and \(|w-1|^2=2(1-\Re w)\). With \(w=-z^p\), adding
\[
 2(1+\cos py)\sum_{n>p}b(b+1)|F_n|
\]
to the folded polynomial dominates its possible negative error, vanishes to second order at contact points, and preserves their values and derivatives. Thus \(D\ge0\) as required.

By Fej\'{e}r--Riesz factorization \cite{Szego}, \(D=|\sum_{j=0}^p a_j z^j|^2\). This one-variable factorization also follows by reciprocally pairing the off-circle roots after multiplying by the appropriate Laurent power; the on-circle roots have even order by nonnegativity and are divided equally. Normalization follows by evaluating at a point of strict positivity (or take all zero if the polynomial vanishes). Let \(U=|a_0|^2+|a_p|^2\), \(V=\sum_{j=1}^{p-1}|a_j|^2\). Then \(D_0=U+V\), \(D_p=a_p\bar a_0\) and \(T=V+|a_0-a_p|^2\). For \(p\ge3\), \(D_{p-1}=a_{p-1}\bar a_0+a_p\bar a_1\) with distinct intermediate indices, so \(|D_{p-1}|\le\sqrt{UV}\). Apply \(2r\sqrt{UV}\le r^2U+V\le T+2r^2\Re D_p\). For \(1\le j<p\), the first summand \(a_j\bar a_0\) of \(D_j\) is bounded by \(|a_0|\sqrt V\); the remaining terms by \(\sqrt{D_0-|a_0|^2}\sqrt V\). Their sum is at most \(\sqrt{2D_0V}\), proving \eqref{eq:fold}. For \(p=2\) the two endpoints share the same middle coefficient: \(D_1=a_1\bar a_0+a_2\bar a_1\), so \(|D_1|\le(|a_0|+|a_2|)|a_1|\le\sqrt{2UV}\). The second inequality therefore holds with \(\sqrt2r|D_1|\) in place of \(2r|D_{p-1}|\).

The error at interior coefficient \(j\) is bounded by
\begin{equation}\label{eq:folderr}
 |D_j-F_j|\le\sum_{\substack{n>p\\i=j}}(b+1)|F_n|+
                \sum_{\substack{n>p\\p-i=j}}b|F_n|,
\end{equation}
and at the top by \(\sum_{n>p}(b(b+1)+b\mathbf1_{i=0})|F_n|\), directly from the replacement and compensating term. The result couples a low and a high coefficient even as \(T\to0\) and does not assume an additional reflection symmetry. For example, at \(p=4\) with no tail, zero contact average forces \(V=0,a_4=a_0\), hence a nonnegative multiple of \(1+\cos4y\); for small \(T\), if \(D_0\le M\), the first three coefficients are bounded by \(\sqrt{2MT}\). The factor \(1+z^4+tz\) as \(t\to0\) shows the square-root scale cannot be uniformly sharpened.\end{proof}

\section{Global interval reduction to a local neighborhood}
\begin{proposition}[Global contact inequality]\label{prop:global} Under \eqref{eq:annulus} and \(F+\eta\ge0,\ 0\le\eta\le10^{-10}\), one has
\begin{equation}\label{eq:globalcontact}
 3\cdot10^{-7}(1-|m_6|)+0.03Y^2+0.001Z^2\le\eta,\qquad
 Y^2=\sum_{i=1}^4c_i^2|m_i|^2,\quad Z=c_5|m_5|,
\end{equation}
\end{proposition} Write \(\epsilon=10^{-10}\). The finite cover in this section proves that every such body enters the local range
\begin{equation}\label{eq:local}
 \delta\le 0.00030,\quad |m_5|\le 0.025,\quad
 \sum_{i=1}^4|m_i|\le 0.004,\quad\sum_{i=1}^4c_i|m_i|\le 0.00022,\quad e\le 0.0004.
\end{equation}
The next section proves \eqref{eq:globalcontact} on this entire range without a discretization of \(\delta\) or the low moments near zero.

\subsection{Initial bootstrap}
Let \(V=\E u^2\), \(V_g=\E g^2\), \(Q_g=\E g^4\) and use \(l_i\ge|m_i|\), \(s_i=c_i l_i\) for current upper bounds. Since \(u\in[-0.026,0.049]\) and \(\E u=-e\le0\), the pointwise bound from \((u+0.026)(0.049-u)\ge0\) gives \(V\le 0.001274\). Expanding \(\E(1-u)^{-2}=1\) gives the exact identity
\[
 e=\E\frac{(3-2u)u^2}{2(1-u)^2},\qquad 1.42V\le e\le1.61V .
\]
The constants follow by bounding the factor on the given interval. In this section use \(F_0\) to denote the shifted mean \(D_*+\E G(u)+\eta\); nonzero coefficients remain unchanged. From \eqref{eq:Gbounds},
\[
 F_0\le D_*+\epsilon+0.116V .
\]
Positivity gives \(|F_i|\le F_0\), by bounding its Fourier integral by the mean. Averaging at \(i\) equally spaced points with the phase of the \(i\)-th harmonic chosen negative gives \(|F_i|\le F_0/2+\sum_{b\ge2}|F_{bi}|\). For \(i=3,4,5\) the tails are less than \(5\cdot10^{-7},3\cdot10^{-10},2\cdot10^{-13}\), respectively: use
\[
 |F_6|\le d_6[(1+e)c_6/2+(7.218+0.049\cdot46)V],\qquad
 |F_j|\le2(1.0513)^3(2.015)^{2j}\sqrt V/(2j)!\ (j\ge8).
\]
The first bound is the radial Taylor expansion, the second follows from the Bessel alternating series first-term bound on the annulus and the radial derivative of \(P_j(u)\), with \(P_j(0)=0\). Sum the successive factorial ratios. Write \(f_i\) for the smaller of the direct mean bound \(F_0\) and the corresponding tail-improved bound (for \(i=1,2\) simply use \(F_0\)). Then
\[
 a c_i|m_i|/2\le f_i/d_i+(b_i+0.049 Z_i)V
\]
from the first expansion in Section 5. This updates \(l_i\) for \(i\le4\) (using \(a\ge1\)). In the block estimates of Section 4 take \(p=4,5\), and let \(V_p,S_p\) be the resulting upper bounds on \(\E H_p^2,\E H_p^3\). Update
\[
 V_g\le V_p+\tfrac12\sum_{i<p}s_i^2,\qquad V=a^2V_g+e^2.
\]
For an improved mean, write \(v=a(g-H_5)\) and \(L=a\sum_{i=1}^4s_i\). Direct expansion using \(u=ag-e\) gives
\[
 \E u^3=a^3\E H_5^3+3\E u^2v-3\E uv^2+\E v^3
               -3e(V-\E v^2)+2e^3.
\]
Because \(V-\E v^2\ge0\), the penultimate term is nonpositive. From \(P_i(u)=u+b_i u^2+O_i(u^3)\), multiply its \(i\)-th Fourier coefficient by the conjugate phase of \(\widehat u(i)\) and use \(|\widehat u(i)|=a c_i|m_i|/2\). The terms of \(3\E u^2v\) are bounded by a linear part minus the exact quadratic part from the first coefficient. The other two terms cost at most \((3\cdot 0.026+L)\E v^2\), since \(u\ge-0.026\), \(|v|\le L\). Hence
\[
 \E u^3\le a^3S_5+2e^3+\sum_{i=1}^4\frac{B_i^2}{4C_i},\quad
 B_i=\frac3{b_i}(f_i/d_i+0.049 Z_i V),\quad
 C_i=\frac12(3/b_i-3\cdot 0.026-L),
\]
by maximizing each upper parabola \(B_i(a c_i|m_i|)-C_i(a c_i|m_i|)^2\) with \(C_i>0\), checked before division. Insert this in \(F_0\le D_*+\epsilon+10^{-5}V+A_3\E u^3+7.65(0.049)^2V\). Twelve iterations, taking minima with available bounds at each step, give by the exact outward tests
\begin{equation}\label{eq:bootstrap}
 V<0.00024,\qquad F_0<8.4\cdot10^{-6},\qquad e<0.0004.
\end{equation}
The last follows from \(1.61V\), and hence \(g=(u+e)/a\) lies in \([-0.026,0.050]\).

\subsection{Two-parameter boxes and block estimates}
For the pair \((t,m)=(|m_5|,|m_6|)\) use closed boxes in \([0,1]^2\) with lower endpoints \(t_0,m_0\). Each box starts with the verified bootstrap bounds and its upper bounds on \(l_5,l_6\). For every pair of powers, Cauchy--Schwarz on the centered powers gives
\[
 |m_{i+j}-m_i m_j|\le\sqrt{(1-|m_i|^2)(1-|m_j|^2)} .
\]
This and the same formula using a conjugate factor give, respectively, the improved upper endpoints \(l_5\le l_1+\sqrt{1-m_0^2}\), \(l_6\le l_1+\sqrt{1-t_0^2}\). Negative differences are discarded by taking the minimum with existing bounds. For \(j=6b+i>6\), \(1\le i\le5\), use
\[
 l_j\le\min\{1,l_i+b\sqrt{1-m_0^2},
       (b+1)l_i+b l_{6-i}+b(b+1)(1-m_0)\}.
\]
The second candidate follows from telescoping powers and \(\E|e^{-6\mathrm i x}-1|^2=2(1-m)\), or more sharply recurrence of covariance with \(m_6\) using the displayed bound and \(m\le1\). The third follows by the folding identity's power inequality in Section 7 applied to \(e^{-6\mathrm i x}\), with expectation. For multiples of six above six use the bound one.

We use the Section 4 estimates with \(p=5,6\), weight variable \(r=s^2\). Given block norm coefficients \(L_j\) at first indices, let
\[
 S_p=\tfrac34\sum_{j,k}L_j L_k c_{j+k},\qquad V_p=\tfrac12\sum_{\text{blocks}}\text{energy bound}.
\]
For the absolute correlations use \eqref{eq:wone}; when \(p=6\), also use the direct \(\sum_{j\ge6}c_j c_{j+i}l_jl_{j+i}\) bound and take the minimum. Its tail beyond \(j\ge120\) is at most \(B_6\sum_{b\ge20}c_{6b}^2\) by Cauchy--Schwarz on two groups of six consecutive moments, both having square sum at most \(B_6\). Use \eqref{eq:wlow} and the sum of individual squares, taking the smaller value, for low differences; use \eqref{eq:whigh} for high blocks. With \(w_0\le2V_6\), compute a fourth-moment upper bound \(Q_6\) via \eqref{eq:quartic} and the unweighted alternative, taking \(q_0=7.5,q_1=5.7\) and using \(|a_6|\ge c_6m_0\).

A second grouping for \(p=5\) starts with \(5,6,\ldots,10\) and thereafter length-five blocks from 11 onwards. Set \(R=c_5/c_6,d_i=c_{6+i}/c_6,y_i=|m_{6+i}|\), \(i=1,\ldots,4\). The centered fifth power tested against the first five powers and separation of the first coefficient give
\[
 \sum_{i=1}^4(y_i-l_5l_{i+1})_+^2\le
 B_5(1-t_0^2)-(m_0-l_5l_1)_+^2
\]
(its positive part is a safe upper bound). Expand the first group's squared norm using the two initial coordinates separately. Dividing by \(c_6^2 r^{10}\), the upper bound is \(A_0+D_0r^2\), where
\begin{align*}
 A_0&=R^2l_5^2+2R l_5 l_6 l_1,\\
 D_0&=l_6^2+\max\sum_{i=1}^4\{B_4d_i^2y_i^2+2d_i(Rl_5 l_{i+1}+l_6l_i)y_i\}.
\end{align*}
The first cross exponent is 11, safely replaced by 10, while all other exponents are at least 12. Use \eqref{eq:trust} for the indicated constrained maxima, and the corresponding energy with just the sum of squared terms. For any \(q>0\),
\[
 c_6r^5\sqrt{A_0+D_0r^2}
 \le\tfrac12 c_6\{(q+A_0/q)r^5+(D_0/q)r^7\},
\]
by the arithmetic--geometric mean inequality. The program selects a positive \(q\) near \(\sqrt{A_0+D_0(0.88)^2}\), safe for any such choice (using interval operations when it is enclosed). On later blocks starting at \(j=5b+1\) with \(b\ge2,l_j<1\), put \(h=(c_{j+1}/c_j)^2\) and \(P_0=\sum_{i=1}^4(l_i c_{j+i}/c_j)^2\). The four remaining squared moment magnitudes sum to at most \(B_5-|m_j|^2\); expanding the norm and using Cauchy--Schwarz bounds the scaled squared block norm by
\[
 (1-B_4h)_+ l_j^2+B_4hB_5+2l_j\sqrt{P_0B_5},
\]
and the scaled energy by \((1-h)l_j^2+hB_5\). Take minima of the block/V/S upper bounds with those of the original grouping.

In all groupings \(p\ge4\), \(c_{bp}\le a_p/b^2\), \(a_p=0.51/p^2\). The last retained block has \(b=N=50\). The omitted aggregate norm weights are bounded by \(W=B_pa_p/N\) and the sum of omitted weights times \(c\) at the same or greater index is at most \(J=B_pa_p^2/(3N^3)\), using integrals of \(x^{-2}\) and \(x^{-4}\) over \([N,\infty)\). Thus the energy sum adds \(J\), the cubic upper bound before multiplying by \(3/4\) adds \(J(2\sum L_j+W)\), since mixed terms use the decreased weight at the omitted index. Single correlation sums add \(J\); for \(p=6\) the omitted high-difference blocks add at most \((\sum L_j+W)^2J\) to the squared sum by \eqref{eq:whigh}. All series have nonnegative bounding terms.

\subsection{Low-frequency and mean tests}
For \(i\le p\) the quadratic coefficient has the bound
\begin{equation}\label{eq:lowcorr}
 |\widehat{g^2}(i)|\le\tfrac14\sum_{j=1}^{i-1}s_j s_{i-j}
       +\tfrac12\sum_{j=1}^{p-1}s_jc_{i+j}l_{i+j}+\tfrac12 w_i^{(p)}.
\end{equation}
This is the separation of equal-sign frequency pairs and opposite-sign pairs with smaller index below \(p\) or both above it. For \(p=5\) the convex-order interpolation in \eqref{eq:generalconvex} is bounded with
\[
 L=1+2\sum_{i=1}^4l_i,\qquad
 \mathcal C(u,v)=L\{u+(v-u)2l_5/(L+l_5)\}
\]
for \(v\ge u>0\), monotone in both \(L,l_5\). Use \(\norm{H_5}_4\le\mathcal C(0.012435,0.017952)\), and
\[
 -g\le \mathcal C(0.01152,0.01665)+\sum_{i=1}^4s_i,\quad
 g\le \mathcal C(0.02296,0.03312)+\sum_{i=1}^4s_i.
\]
Take also the range bounds after \eqref{eq:bootstrap}, writing \(-L_-,L_+\) for the tightened endpoints. For \(Q_g\) use the minimum of \(\max(L_-^2,L_+^2)V_g\) and the fourth power of
\[
 \norm{H_p}_4+[ (\sum_{i<p}s_i)^2\sum_{i<p}s_i^2/2]^{1/4},
\]
by the triangle inequality, bounding the low part's fourth moment by its sup squared times its second moment. Update \(V_g\) by the second-moment block estimate and also \(V\).

Write \(U_i,C_i,E_i\) for upper bounds on \(|\widehat{g^2}(i)|,|\widehat{g^3}(i)|,|\widehat{R_i(g)}(i)|\). Use \eqref{eq:lowcorr} or \(V_g\), \(C_i\le\sqrt{V_gQ_g}\) by Cauchy--Schwarz, and \(E_i\le Z_{4,i}Q_g\). With the six-block estimate also use
\[
 X^2=\norm{g-g_*}_2^2\le V_g-G_2^*+0.000323(1-m_0).
\]
Indeed the cross-term loss is \(\sum_{b\ge1}c_{6b}^2(1-\Re m_{6b})\le\delta\sum b^2c_{6b}^2\le 0.014^2\pi^2\delta/6<0.000323\delta\). For nonmultiples of six subtract the reference coefficients (which vanish), factor the cubed difference and apply Cauchy--Schwarz, obtaining \(C_i\le X(\sqrt{Q_g}+0.012435Q_g^{1/4}+0.012435^2)\). If \(|g|\le 0.025\), the mean value bound gives also \(E_i\le Z'_{4,i}X\).

For \(v=g-H_p\) use the exact cubic identity
\[
 \E g^3=\E H_p^3+3\E g^2v-3\E gv^2+\E v^3,
 \qquad \E g^4\le\E H_p^4+4\E g^3v
\]
(the last is convexity of the fourth power). If \(a_0\le3A\le b_0\), \(u_0\le4B\le w_0\), \(0<A\le2, B>0\), solve \eqref{eq:pj}--\eqref{eq:radial} for
\[
 3A\widehat{g^2}(i)=\frac{3A}{\beta_i}
  \left((-1)^i F_i/d_i-\alpha_i\widehat g(i)
                     -\gamma_i\widehat{g^3}(i)-\widehat{R_i(g)}(i)\right).
\]
Combine the third-moment terms with the fourth, and pair with the low frequency of \(v\). The exact negative term is \(-3A\alpha_i(c_i|m_i|)^2/(2\beta_i)\); for \(-3A\E gv^2+A\E v^3\) bound using \(g\ge-L_-\), \(\norm v_\infty\le\sum_{j<p}s_j\), \(\E v^2=\frac12\sum_{j<p}(c_j|m_j|)^2\). Thus each correction is bounded by \(B_i\sigma_i-C_i'\sigma_i^2\), \(\sigma_i=c_i|m_i|\), where
\begin{align}
 B_i&=\frac{b_0}{\beta_i^-}(f_i/d_i^-+E_i)
         +\max|4B-3A\gamma_i/\beta_i|\, C_i,\notag\\
 C_i'&=\frac{0.995 a_0}{2\beta_i^+}
                   -\frac{b_0 L_-+2\sum_{j<p}s_j}2.\label{eq:price}
\end{align}
All endpoint superscripts refer to the table. In \texttt{price}, add the maximum of each such parabola on \([0,s_i]\), denoting the sum of its first \(n\) terms by \(\mathcal P_n\). The loss sum in \(C_i'\) always contains all the low indices, including any not yet priced. The positive denominator \(C_i'\) is verified before division; the maximizing point is \(\min(s_i,B_i/(2C_i'))\), with enclosing intervals when its parameters vary.

For the shifted mean use \(u=ag-e\) and \eqref{eq:Gbounds}. Expanding \(A_3\E u^3+7.65\E u^4\) gives cubic and quartic coefficients
\[
 A=a^3(A_3-30.6e),\qquad B=7.65a^4.
\]
By \eqref{eq:bootstrap}, \(5.87\le3A\le5.92,30.6\le4B\le30.66,A\le1.972,B\le7.663\). The remaining terms satisfy
\[
 a^2(-3A_3e+45.9e^2)V_g-A_3e^3+7.65e^4\le-8.3V_g^2.
\]
Indeed \(e\ge1.42V\ge1.42V_g\), \(e\le 0.0004\), so \(-3A_3+45.9e\le-5.8949\); the last two terms are nonpositive. With \(V_g\ge(c_5^2t_0^2+c_6^2m_0^2)/2\), the test mean is
\begin{equation}\label{eq:mean}
 F_0\le D_*+\epsilon+0.00001 V+1.972S_p+7.663Q_p
     -8.3\left(\frac{c_5^2t_0^2+c_6^2m_0^2}{2}\right)^2+\mathcal P_{p-1},
\end{equation}
with \(Q_5=\mathcal C(0.012435,0.017952)^4\) and \(Q_6\) as above.

\subsection{Simultaneous fifth and sixth harmonic test}
When the bounds give \(L_-\le 0.022,L_+\le 0.031\), apply \eqref{eq:T1} with \(p=6,A=1.95,B=7.7\) and only price the first four low terms in \eqref{eq:price}. Apply \eqref{eq:fold} to \(F+\eta\), and choose phase \(\omega=-\overline{m_5}/|m_5|\) if \(m_5\ne0\) (any unit phase otherwise). The resulting inequality is
\[
 0\le T+\eta+2r^2\Re D_6-2r\Re(\omega D_5),\quad 0\le r\le1.
\]
The chosen phase gives \((-1)^5\omega\widehat g(5)=Z/2\), where \(Z=c_5|m_5|\). Use \eqref{eq:pj} on the last Fourier coefficient and retain its coupling with the cubic and quartic low-frequency terms instead of separately pricing it. The preceding nonnegative expression is then bounded above by
\begin{align}
 &\epsilon+1.95(S_6-G_3^*)+7.7(Q_6-G_4^*)+0.729\cdot10^{-6}(1-m_0)+\mathcal P_4\notag\\
 &+\tfrac12(5.85L_-+2\sum_{i=1}^5s_i)Z^2+2r^2|D_6|+2r|D_5-F_5|-0.995 r d_5Z\notag\\
 &+|5.85 Z-2rd_5\beta_5|U_5+|30.8 Z-2rd_5\gamma_5|C_5+2rd_5E_5.\label{eq:combined}
\end{align}
Indeed the linear term from the first coefficient of \(p_5\) is \(-r d_5\alpha_5Z\); the next two combine with the corresponding low-loss coefficients \(3A Z\) and \(4B Z\), giving the two displayed absolute difference factors. The remaining radial remainder plus the folding error are bounded by the final term and the explicit \(|D_5-F_5|\) term. Here \(Z\) is enclosed between \(c_5t_0\) and \(s_5\). Choose any test \(r\) within \([0,1]\) for the fixed box; the program tries 0, 1 and a binary number near \(5.85Z/(2d_5\beta_5)\) to reduce the quadratic coefficient, checking its range. A negative upper bound for any trial excludes that entire box.

For completeness the coefficient bounds used in this test are
\begin{align}
 |F_j|&\le d_j(1.001s_j/2+\beta_j^+U_j+\gamma_j^+ C_j+E_j),\quad j=6,7,\notag\\
 |F_7|&\le3.53\cdot10^{-7} X,\notag\\
 |D_6|&\le |F_6|+2|F_7|+1.9\cdot10^{-8}\sqrt{V_g},\notag\\
 |D_5-F_5|&\le|F_7|+2\cdot10^{-14}\sqrt{V_g}.\label{eq:highF}
\end{align}
In the first row take \(s_7=c_7l_7\). The direct derivative bound on the stated range is \[|d_j p'_j(s)|\le2(0.969)^{-3}1.9774^{2j}/(2j)!.\] This follows from \(d_jP'_j(u)=2(1-u)^{-3}J_{2j}(k/(1-u))\), the scale factor \(a\) and the positive real Bessel alternating-series upper bound (the factor \(a^{-2}\) after replacing \(1-u=a(1-s)\) is at most one). Subtract \(p_j(g_*)\) for frequencies not divisible by six and use \(X\) as above. Alternatively subtract \(p_j(0)\) for any nonzero frequency, using \(\sqrt{V_g}\). Summing the tail in \eqref{eq:folderr} gives the last two rows: the fifth coefficient receives the $j=7$ term and terms with indices at least 11; the top receives at most twice the $j=7$ term, plus the stated remaining factorial tail. These inequalities can be checked by the successive ratio \(1.9774^2/((2j+1)(2j+2))\), allowing polynomial factors in \(b=\lfloor j/6\rfloor\). The coefficient table and density estimate give the first row.

\subsection{Complete coverage and arithmetic conventions}
Starting with \eqref{eq:bootstrap}, every two-dimensional closed parameter box is processed by updating the moments, recomputing \(V_p,S_p,Q_p\), the pressure estimates, and the mean, and using \eqref{eq:pj} to tighten
\[
 l_i\leftarrow\min\left(l_i,
 \frac{2}{0.995c_i}(f_i/d_i^-+\beta_i^+U_i+\max|\gamma_i|C_i+E_i)\right),
 \quad i=1,\ldots,5.
\]
The more costly mixed and six-block bounds are enabled on smaller boxes by \(l_5<0.88\) and \(l_5<0.19\); skipping an optional bound never invalidates a previous upper bound. There are at most twelve refinement iterations per box; if refinement stalls it may instead be subdivided. The verified classification of leaves has five possibilities:
\begin{enumerate}
 \item the covariance restriction contradicts a box's lower endpoint;
 \item all points enter the neighborhood \eqref{eq:local};
 \item the mean bound \eqref{eq:mean} is strictly negative;
 \item \eqref{eq:combined} is strictly negative for one permitted \(r\);
 \item after low-frequency refinement the tightened upper endpoint for \(|m_5|\) falls strictly below its lower endpoint (the initial covariance category already checks both \(|m_5|\) and \(|m_6|\); the later refinement only updates the first five moment bounds).
\end{enumerate}
In other cases subdivide one coordinate at its binary midpoint, keeping both closed halves so endpoints cannot be missed. The depth limit 46 makes uncovered boxes a failure, not a permitted approximation. Executing \texttt{cover.cpp} gives 4115 nodes, maximal depth 33 and leaf counts \(0,547,8,1425,78\) in those five categories. Their sum $2058=(4115+1)/2$ is the leaf count of a completed full binary tree. The rejected categories are impossible under \(F+\eta\ge0\). Every remaining box lies in \eqref{eq:local}. This establishes the global reduction.

The continuous-parameter certificate is evaluated by the original \texttt{cover.cpp} using 64-bit IEEE binary64 arithmetic, round-to-nearest, gradual underflow and no excess intermediate precision, contraction, or fast math (cf. \cite{Tucker}). Its static assertions require \texttt{is\_iec559}, 53-bit mantissas (\texttt{DBL\_MANT\_DIG}), and zero \texttt{FLT\_EVAL\_METHOD}; the runtime entry asserts that \texttt{fegetround()} equals \texttt{FE\_TONEAREST} and a positive successor of zero, and compile-time guards reject fast math and disabled assertions. The proof-enclosing operations are addition, subtraction, multiplication, division and square root, along with exact comparisons, min/max, absolute value and \texttt{nextafter}; no sine, cosine, log, exp or other transcendental library evaluation is used. Under nearest correctly rounded binary64 operations, each exact result lies between the adjacent representable values of the rounded result; extend the lower and upper endpoints by \texttt{nextafter} toward the appropriate infinity. Decimal literals are enclosed by extending two representable values on each side. Positive-part truncation before square roots is used only where the mathematical quantity is known nonnegative, or the bounding formula itself requires the positive part. Interval tests in all rejection and acceptance comparisons use strict conservative endpoints: an upper bound is certified negative only if its right interval endpoint is negative, and a local membership test uses upper endpoints strictly below the required bounds. Midpoints of the binary subdivisions are exact binary fractions at the attained depth. Ordinary rounded choices of multipliers, the tested scalar trial \(r\), and subdivision order do not certify signs. The program's positive-denominator tests and assertions are enabled, and the final assertion proves no open leaf. This is a continuous interval certificate over the square, not a sampled test on a finite set of moment possibilities.

\section{Local rigidity without a positive exclusion radius}
Assume \eqref{eq:local} and \(F+\eta\ge0\). In this section \(l_i=|m_i|\), \(s_i=c_i l_i\), \(d=\sqrt\delta\), \(Y=(\sum_{i=1}^4s_i^2)^{1/2}\), \(Z=s_5\). Let \(H=H_6\), \(v=g-H\), \(X_H=\norm{H-g_*}_2\), \(X=\norm{g-g_*}_2\). Equation \eqref{eq:generalconvex} bounds \(|H|\le1.058\cdot 0.02296<0.02430\) and \(|v|\le 0.00022+c_5\cdot 0.025<0.000726\). To sharpen the upper endpoint of \(g\), use \(H_5\) instead, obtaining
\[
 \max g\le1.008\left(0.02296+\frac{2t}{1.008+t}(0.03312-0.02296)\right)+0.00022<0.025 .
\]
The upper-bound function is monotone in its low-moment factor and \(t\). The lower endpoint using \(H\) and the actual low-part bound is \(g>-1.058\cdot 0.01152-0.000726>-0.014\). Also
\[
 \norm g_4\le1.058\cdot 0.012435+0.000726<0.01389.
\]
Here and in the subsequent estimates \(t=l_5,m=m_6\).

For \(b\ge1,1\le i\le5\) the following sharper moment errors follow from powers of \(w=e^{-6\mathrm i x}\):
\begin{equation}\label{eq:localmom}
 \begin{split}
 |1-m_{6b}|&\le\min(b^2\delta,b\sqrt{2\delta}),\\
 |m_{6b+i}|&\le(b+1)l_i+b l_{6-i}
                     +\min(b(b+1)\delta,b\sqrt{2\delta}).
 \end{split}
\end{equation}
For the first, the Taylor fold at one is \(1+b(w-1)\), whose error is bounded by \(b(b-1)(1-\Re w)\) using the sum of \(|w^j-1|\). Average and use \(m_6=m\) real. The second uses \(1-b(\bar w-1)\) and the error from Section 7, then multiplies by \(e^{-\mathrm i\, i x}\) and integrates. The other error alternatives follow by \(|w^b-1|\le b|w-1|\) and \(\E|w-1|\le\sqrt{2\delta}\); for the second take also the larger displayed low-moment term.

By Parseval and \eqref{eq:localmom},
\begin{equation}\label{eq:normlocal}
 \begin{split}
 X_H^2&\le 0.000030d^2+0.0014dY+0.0019dZ+0.20Y^2+0.46Z^2=:L,\\
 X^2&=X_H^2+(Y^2+Z^2)/2,\\
 X&\le 0.0055d+0.85Y+0.98Z=:\mathcal X,\qquad X<0.00056.
 \end{split}
\end{equation}
We detail the arithmetic. At \(n=6b+i\ge6\), bound the moment difference by \(z_b d+\sum_{j=1}^5v_{n,j}s_j\), where
\[
 z_b=\min(0.017321b(b+1),1.4143b),\quad
 v_{n,j}=((b+1)\mathbf1_{i=j}+b\mathbf1_{i=6-j})/c_j.
\]
This uses \(d\le\sqrt{0.00030}<0.017321\) and is valid also for \(i=0\) with zero low coefficients. Sum its square with weight \(c_n^2/2\). For \(b<5000\) sum the rational contributions rounding up to denominator \(10^{20}\). In the tail use \(c_n\le 0.014/b^2,v_{n,j}\le100b,z_b\le1.415b\), and \(\sum_{b\ge5000}b^{-2}\le1/4999\). The resulting quadratic matrix in the five \(s_j\)'s is majorized diagonally by weighted row sums with weight vector \((1,1,1,2,2)\), using \(2s_is_j\le s_i^2 w_j/w_i+s_j^2 w_i/w_j\). Bound the first four mixed coefficients against \(d\) by their Euclidean norm. These yield the first row of \eqref{eq:normlocal} by exact fraction checks. Orthogonality proves the second. Expanding the square of the proposed \(\mathcal X\), each coefficient dominates its counterpart in the first two rows. Finally \(d\le\sqrt{0.00030}\), \(Y\le 0.00022,Z\le c_5\cdot 0.025\) in the quadratic bound for $X^2$ gives the stated bound on \(X\).

\subsection{Quantitative cubic decrease}
For the high part \(H\), partition \(Z_s\) in \eqref{eq:cubic} from index 6 into length-six blocks with bounds \(c_{6b}s^{12b}L_b\). All \(L_b\le1.058\) from \(B_6\le1+2\sum_{i=1}^5l_i\) and \eqref{eq:local}. Put
\[
 Q_1=34Y+48Z+0.04d,\qquad R_1=11.4Y+14.7Z.
\]
The exact rational checks in \texttt{check\_geometry} within \texttt{contact.py}, using \eqref{eq:localmom} for the first block, give
\[
 \norm{(c_{6+i}|m_{6+i}|/c_6)_{i=1}^5}_2\le Q_1,
 \qquad \norm{(c_{6+i}l_i/c_6)_{i=1}^5}_2\le R_1 .
\]
For the former the low coefficients form the displayed five-column matrix from \(v_{n,j}\) multiplied by the ratios \(c_{6+i}/c_6\); its first four columns have Gram row-sum bound \(34^2\), the last column has norm below 48, and the \(d\) coefficients have norm less than 0.04. For the latter, the first four individual ratios divided by \(c_i\) are below 11.4 and the fifth below 14.7. The first block split and \(B_5\le1.008\) yield
\[
 L_1\le\sqrt{m^2+2R_1Q_1+1.008Q_1^2}
 \le1-\delta+\delta^2/2+R_1Q_1+0.51Q_1^2 ,
\]
using \(\sqrt{1+s}\le1+s/2\). For \(b\ge2\), let \(r_b=c_{6b+1}/c_{6b}\). Separate the first coordinate of a unit vector in the weighted Gram matrix and let the rest have norm \(z\). Its diagonal contribution is at most \(1-(1-r_b)z^2\), and the off-diagonal ones at most
\[
 2\norm{(l_i)_{i=1}^5}_2 z\sqrt{1-z^2}
       +\sqrt{8\sum_{i=1}^4l_i^2}\,z^2.
\]
The remaining Gram submatrix's off-diagonal Frobenius norm is bounded by the square root here (each distance occurs at most eight times). Cauchy--Schwarz on \((\sqrt{1-z^2},z)\) and completing the square against \(-(1-r_b)z^2\) give
\[
 L_b\le1+[3(31.5Y)^2+(49.5Z)^2]/(1-r_b).
\]
For the cubic polynomial in the bounds \(L_b\) from \eqref{eq:cubic}, multiplied by \(A=1.95\), the derivative at the all-one sequence is
\[
 w_b=\tfrac32 A c_{6b}\sum_{j\ge1}c_{6j}c_{6(j+b)} .
\]
The rational weight estimates give \(2.30\cdot10^{-6}<w_1<2.31\cdot10^{-6}\) and \(\sum_{b\ge2}w_b/(1-r_b)<3.5\cdot10^{-6}\). To verify them, take the inner sums through 80 and use \(c_{6j}\le 0.014/j^2\) and \(\sum_{j>80}j^{-4}\le1/(3\cdot80^3)\). For the outer weighted sum tail use \((1-r_b)^{-1}\le4b\), \(\sum_j c_{6j}\le2\cdot 0.014\), and \(\sum_{b>80}b^{-3}\le1/(2\cdot80^2)\). First lower the first block from one to \(1-\delta\), costing \(-w_1\delta\) plus error at most \(w_1\delta^2/2\) from its square. Increase to the permitted actual bounds, along which every partial derivative is at most \(1.058w_b\) by positivity of the coefficients and the uniform block bound. Since \(\delta\le 0.00030\), the result is
\begin{equation}\label{eq:cubicdecrease}
 A(\E H^3-G_3^*)\le-2.29\cdot10^{-6}d^2
  +2.5\cdot10^{-6}(R_1Q_1+0.51Q_1^2)
  +4\cdot10^{-6}[3(31.5Y)^2+(49.5Z)^2] .
\end{equation}

\subsection{Low-frequency costs at exact contacts}
Apply Section 7 to \(F+\eta\), \(p=6\); use \(T_+=T+\eta\). Its coefficients satisfy
\begin{equation}\label{eq:localtail}
 |D_i-F_i|\le10^{-6}X\ (1\le i\le4),\quad
 |D_5-F_5|\le3.6\cdot10^{-7}X,\quad
 |D_6-F_6|<0.00038\cdot10^{-6}.
\end{equation}
At \(|g|\le 0.025\) the derivative bound from the Bessel alternating series is \(d_j|p'_j(s)|\le U_j=2(0.975)^{-3}(1.966)^{2j}/(2j)!\), \(j\ge7\), including every point between \(g,g_*\) and zero. For nonmultiples of six subtract the reference term, to get \(|F_j|\le U_jX\); for multiples \(j\ge12\), subtract the constant to use \(U_j\norm g_2\). The factorial ratio is \((1.966)^2/((2j+1)(2j+2))\); summation gives \(U_7<3.20\cdot10^{-7}\), \(\sum_{j\ge8}(\lfloor j/6\rfloor+1)U_j<1.1\cdot10^{-8}\), \(\sum_{j\ge7}b(b+1)U_j<6.6\cdot10^{-7}\) and \(\sum_{j\ge12}b(b+2)U_j<10^{-15}\), \(b=\lfloor j/6\rfloor\). Inserting these into \eqref{eq:folderr} (with only one term of weight one for the alias from seventh to fifth) proves \eqref{eq:localtail}.

By \eqref{eq:normlocal}, \(\norm g_2\le 0.01029+X\le 0.01085\), \(\E|g|^3\le 0.01085(0.01389)^2<2.1\cdot10^{-6}\), and
\[
 |\widehat{g^2}(6)|\le\tfrac12\sum_{b\ge1}c_{6b}c_{6(b+1)}
       +X(\norm g_2+\norm{g_*}_2)<0.000041.
\]
The reference sum is below \(2.83\cdot10^{-5}\) by the rational sum and tail estimate in \texttt{check\_weights} in \texttt{contact.py}. The difference of squared functions is bounded by \(X(\norm g_2+\norm{g_*}_2)\) by Cauchy--Schwarz. As \(m\ge 0.99970\), the expansion for \(p_6\), using \((36.926+184\cdot 0.025)\E|g|^3<46.1\E|g|^3\) for third and higher terms, and \eqref{eq:localtail} give
\begin{equation}\label{eq:contacttop}
 0<2\Re D_6<0.116\cdot10^{-6},\qquad D_0=T_++2\Re D_6<0.23\cdot10^{-6}.
\end{equation}
The last inequality uses \(T\le 0.25X^2\) from \eqref{eq:T3} and the allowed \(\eta\). For the strict lower bound, the leading term \(d_6\alpha_6c_6m/2\) exceeds the sum of the absolute quadratic and higher bounds and folding error, with the table's endpoints.

Write \(h_j=3A/\beta_j\), \(f_j=h_j/d_j\), \(1\le j\le5\). Solving \eqref{eq:radial} as in \eqref{eq:price}, replacing the actual low coefficient by the folded one plus \eqref{eq:localtail}, yields
\begin{equation}\label{eq:localpressure}
 \E[(3Ag^2+4Bg^3)v]\le
 \sum_{j=1}^5(f_js_j|D_j|-h_j\alpha_j s_j^2/2)+(0.055Y+0.014Z)X.
\end{equation}
In detail, the cubic residual after substituting the quadratic one is \((4B-h_j\gamma_j)\widehat{g^3}(j)-h_j\widehat{R_j(g)}(j)\). For these non-six-multiple frequencies subtract the reference terms and use
\[
 |\widehat{g^3}(j)|\le(\norm g_4^2+\norm g_4\norm{g_*}_4+\norm{g_*}_4^2)X
 \le 0.00059 X,
 \qquad |\widehat{R_j(g)}(j)|\le Z'_{4,j}X.
\]
The bounds follow by factoring the difference of cubes and applying Cauchy--Schwarz/H\"older, and applying the remainder's derivative bound. Using interval endpoints for each coefficient and \eqref{eq:localtail}, the \(\ell^2\)-norm of the first four residual linear coefficients is less than 0.055 and the fifth less than 0.014, as verified by \texttt{check\_pressure} in \texttt{contact.py}.

For the first four coefficients use \(|D_j|\le\sqrt{2D_0T_+}\) from \eqref{eq:fold}. Cauchy--Schwarz followed by the weighted square inequality with \(0.025T_+\) allowance bounds their positive contribution by \(0.025\,T_+ + 0.20\,Y^2\): the exact check gives \(\sum_{j=1}^4 f_j^2\cdot2(0.23\cdot10^{-6})/0.1<0.20\). Their negative contribution is at most \(-0.57Y^2\) because each \(h_j\alpha_j/2>0.57\). For the fifth, take \(r=f_5 Z/(2\cdot 0.975)\le1\), which follows from the exact endpoint check and \(Z\le 0.025\,c_5\). The coupled bound in \eqref{eq:fold} gives
\[
 f_5 Z|D_5|\le 0.975 T_++ f_5^2Z^2(2\Re D_6)/(4\cdot 0.975).
\]
Subtracting \(h_5\alpha_5Z^2/2\) gives \(0.975 T_+-0.074 Z^2\) by the verified coefficient check. Altogether the low-pressure estimate is \(T_+-0.37Y^2-0.074Z^2+(0.055Y+0.014Z)X\).

Finally split \(v=v_4+v_5\) into its first four and fifth frequencies. In the cubic identity the remaining term satisfies
\begin{equation}\label{eq:lastcost}
 A(-3\E gv^2+\E v^3)\le 0.042Y^2+0.045YZ+0.001Z^2.
\end{equation}
The first pure contribution is bounded by \(3A(0.014)Y^2/2\) since \(g\ge-0.014\). For pure fifth frequency, \(\E g v_5^2\) uses only frequency ten of \(g\), because \(\E g=0\); from \eqref{eq:localmom}, \(s_{10}\le c_{10}(2l_4+l_2+2\delta)\). The cross contribution is bounded by \((6A/4)YZ\, (\sum_{i=1}^4(s_{5-i}+s_{5+i})^2)^{1/2}\) by expansion of the cosine products and Cauchy--Schwarz. The square root is below 0.015 by \eqref{eq:local}, \eqref{eq:localmom}. For the cubic term use \(\norm v_\infty<0.000726\) and \(\E v^2=(Y^2+Z^2)/2\). These give the allowances in \eqref{eq:lastcost}.

\subsection{Exact negative form}
Combine \eqref{eq:T2}, \eqref{eq:cubicdecrease}, \eqref{eq:localpressure} with the coefficients just priced, and \eqref{eq:lastcost}; cancel the actual \(T\) from both sides using \(T_+=T+\eta\). With \(x=0.001d\), this yields
\begin{align}
 -\eta\le{}&-2.29x^2+2.5\cdot10^{-6}(R_1Q_1+0.51Q_1^2)\notag\\
 &+4\cdot10^{-6}[3(31.5Y)^2+(49.5Z)^2]+0.029L\notag\\
 &+0.042Y^2+0.045YZ+0.001Z^2-0.37Y^2-0.074Z^2
                   +(0.055Y+0.014Z)\mathcal X.\label{eq:negative}
\end{align}
Here \(d=1000x\), and \(L,\mathcal X,Q_1,R_1\) are the explicit homogeneous expressions above. Thus this is a quadratic form with rational coefficients. Taking the negative gives the quadratic form with symmetric matrix, in the ordered coordinates \((x,Y,Z)\),
\[
 M=\begin{pmatrix}
 {35449}/{25000}&-{86927}/{500000}&-{69233}/{1000000}\\
 -{86927}/{500000}&{2611001}/{10000000}&-{1175791}/{20000000}\\
 -{69233}/{1000000}&-{1175791}/{20000000}&{157187}/{5000000}
 \end{pmatrix}.
\]
For example \(M_{11}=2.29-2.5\cdot10^{-6}\cdot 0.51\cdot40^2-0.029\cdot30=35449/25000\); the mixed entries are half the coefficients of the corresponding cross terms, with sign reversed. Its exact leading principal minors are
\[
 \frac{35449}{25000},\qquad
 \frac{1062513389}{3125000000},\qquad
 \frac{312134123667827}{10^{17}}.
\]
After subtracting \(\operatorname{diag}(0.3,0.03,0.001)\), these minors are respectively
\[
 \frac{27949}{25000},\qquad
 \frac{2851693181}{12500000000},\qquad
 \frac{27850011569351}{50000000000000000}.
\]
All positive, they prove positive definiteness by Sylvester's criterion, with entries and minors checked by exact rational arithmetic in \texttt{contact.py}. Consequently the right side of \eqref{eq:negative} is at most \(-0.3x^2-0.03Y^2-0.001Z^2\), establishing \eqref{eq:globalcontact}. This final inequality holds for all values in \eqref{eq:local}, including arbitrarily small nonzero \(\delta,Y,Z\) and the zero triple.

\section{Extremizer, stability and sharp exponent}
Suppose first \(\kappa(\Omega)\ge k\). Then \(\kappa>k_0\), so the annulus condition holds. By continuity along rays from zero, \(F(y)\ge0\) at frequency \(k\); apply \eqref{eq:globalcontact} with \(\eta=0\). Rotate to take \(m_6=1\). Then \(m_1=\cdots=m_5=0\), since \(Y=Z=0\) and each \(c_j>0\). The argument of Section 3 shows \(\mu\) is the uniform six-root probability. The function \(h=a(1-g)\) is therefore exactly the centered dodecagon polar support function after determining \(a\) by area. Thus \(\Omega=P\) up to rotation, proving \(\kappa(\Omega)\le k\) and uniqueness.

Let \(\Delta=k-\kappa(\Omega)\ge0\). If \(\kappa\le k_0\), then \(\Delta>2\cdot10^{-6}>10^{-8}\), giving the asserted bound. Otherwise \eqref{eq:annulus} holds; the radial derivative of the normalized Fourier transform is bounded in magnitude by \(\pi^{-1}\int_\Omega|z|\dd z\le1.051\). At frequency \(\kappa\) all angular values are nonnegative (by continuity and the defining property of the first zero), so \(F\ge-1.051\Delta\). All centered bodies in the annulus, including \(P\), have \(d_H^*\le 0.076\): their radial functions differ by at most the annulus width, and evaluating each ray of their radial sets gives this Hausdorff bound. If \(1.051\Delta>10^{-10}\), we have \(10^{-8}d_H^{*2}\le5.776\cdot10^{-11}<\Delta\). We may therefore take \(\eta=1.051\Delta\le10^{-10}\) in \eqref{eq:globalcontact} and the local conclusions.

Rotate so \(m_6=m\ge0\), \(d=\sqrt{1-m}\). Push \(\mu\) to its nearest sixth root, breaking ties at the midpoint measurably, for example in the counterclockwise direction, and call the resulting measure \(\nu\). The average angular distance moved is at most \(\pi d/(6\sqrt2)<0.371d\). Indeed for the signed distance \(s\in[-\pi/6,\pi/6]\), \(1-\cos6s\ge72s^2/\pi^2\) (from \(\sin t\ge2t/\pi\) on \([0,\pi/2]\)), whose average is \(1-m\); apply Cauchy--Schwarz.

The kernel of \eqref{eq:polar} is
\[
 \sum_{j\ge1}c_j\cos(jx)=1-\tfrac\pi2|\sin(x/2)|.
\]
This follows by computing the cosine coefficients via product-to-sum and integrating \(\sin(x/2)\) over \([0,2\pi]\); the constant coefficient is zero and the \(j\)-th cosine coefficient is \(2/(4j^2-1)\). Absolute convergence identifies the continuous functions. Its Lipschitz constant is \(\pi/4\), so replacing \(\mu\) by \(\nu\) changes \(g\) in supremum norm by at most \((\pi/4)\cdot 0.371\,d\). Every multiple-of-six moment of \(\nu\) equals one. Any nonmultiple moment is the same as one with index at most three in absolute value (modulo six, with conjugation). Its absolute value is at most \(31.5Y+3\cdot 0.371d\): the original first three moment magnitudes are at most \(31.5Y\) since \(c_i^{-1}\le31.5\) there, and the multiplier \(e^{-\mathrm i jx}\) is \(|j|\)-Lipschitz. Subtracting the uniform six-root measure changes the potential by at most that same bound because \(\sum c_j=1\). Consequently
\[
 \norm{g-g_*}_\infty\le1.41 d+31.5Y.
\]
Since \(a=\norm{(1-g)^{-1}}_2\), \(\rho=1/(a(1-g))\), \(a,a_*\ge1\), and \(|g|,|g_*|<0.025\), the inverse map has supremum-norm Lipschitz bound \((0.975)^{-2}\) and \(|a-a_*|\le(0.975)^{-2}\norm{g-g_*}_\infty\). It follows by adding and subtracting the same reciprocal with reference factor that
\[
 d_H^*\le\norm{\rho-\rho_*}_\infty
 \le\frac{1+1/0.975}{0.975^2}\norm{g-g_*}_\infty\le3.5d+80Y.
\]
Using Cauchy--Schwarz with the weights in \eqref{eq:globalcontact}, we get
\[
 (d_H^*)^2\le\left(\frac{3.5^2}{3\cdot10^{-7}}+
                    \frac{80^2}{0.03}\right)1.051\Delta<10^8\Delta
\]
if \(\Delta>0\), and \(\Delta=0\) is the equality case already proved. This is the claimed global stability bound.

To check the exponent, let \(\Omega_v\) be the polygon with the following twelve consecutive vertex vectors, for small real \(v\):
\[
 \frac{R_*(1+(-1)^jv)}{\sqrt{1-v^2}}(\cos(j\pi/6),\sin(j\pi/6)),
 \qquad j=0,\ldots,11.
\]
It is centrally symmetric since \(j\) and \(j+6\) have the same factor, convex with strictly positive vertex turning angles for sufficiently small \(|v|\), by continuity of the finitely many strict turning angles and sector order. Its area is \(\pi\): adjacent vertex radii have product \(R_*^2(1-v^2)/(1-v^2)=R_*^2\), so each central triangle has area \(R_*^2\sin(\pi/6)/2=\pi/12\). All its vertices are at distance at least and at most \(O(|v|)\) from the reference vertices, and the maximal radius exceeds \(R_*\) by at least \(R_*|v|\). Every rotated reference has circumradius \(R_*\), so \(d_H^*(\Omega_v)\ge R_*|v|\); convex hulls of the close vertex lists bound it also by \(C|v|\).

Let \(\Phi_v(r,y)\) denote its normalized transform. This is smooth in \((v,r,y)\) on compact ranges in question, by parametrizing each central triangle by the standard simplex, whose vertices and Jacobian depend smoothly on \(v\). At every reference edge-normal direction \(y_0\) of physical angle \((2j+1)\pi/12\), reflection about the corresponding physical axis maps vertex index \(m\) to \(2j+1-m\bmod12\), swapping even and odd vertices while fixing the frequency vector. Hence it sends \(\Omega_v\) to \(\Omega_{-v}\), so \(\Phi_v(k,y_0)=\Phi_{-v}(k,y_0)\) is even in \(v\) and \(\partial_v\Phi_0(k,y_0)=0\). By smoothness in angle its absolute value is at most a fixed constant times the angle distance \(b(y)\) to those finitely many normals. At frequency \(k\), \eqref{eq:anglegap} dominates a positive constant times \(b(y)^2\) on the whole angle circle. Taylor's theorem in \(v\), with bounded second derivative on this compact range, gives
\[
 \Phi_v(k,y)\ge c b(y)^2-C|v|b(y)-C v^2\ge-C'v^2
\]
by completing the square. For small \(|v|\), positivity through 3.5 remains uniform by continuity and the preceding positive benchmark margin; the strictly negative radial derivative bound on \([3.5,3.832]\) persists by uniform continuity. Hence \(\Phi_v(k-C''v^2,y)>0\) for all angles with a fixed sufficiently large \(C''\), and all smaller frequencies are positive by the same monotonicity and low-frequency bound. Thus \(\kappa(\Omega_v)\ge k-C''v^2\). Coupled with the global stability estimate and \(d_H^*\asymp|v|\), the deficit has order \((d_H^*)^2\) on this family. No smaller exponent with positive constant can hold.

\section*{AI assistance and author responsibility}
OpenAI ChatGPT assisted with mathematical reasoning, literature examination, editing and LaTeX typesetting. The authors take full responsibility for the content of this paper.

\end{document}